\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\title{Multichannel Scattering in a Twisted Box:\\Detection and Recovery at One Energy}
\author{Lin Tao\\\small Independent Researcher, Shanghai, China\\\href{mailto:teller.lin@outlook.com}{teller.lin@outlook.com}\\\href{https://orcid.org/0009-0004-1291-515X}{ORCID 0009-0004-1291-515X}}
\date{26 December 2026 \quad (Rev.\ 9, research preprint)}
\begin{document}
\maketitle
\begin{abstract}
We study an exact local two-channel Schr\"odinger operator in a three-dimensional cube. A channel-independent boundary twist cannot detect a change of channel basis. With independently controllable twists, we construct three genuine eigenbranch crossings at a common target energy, using only a known weak radial profile and an unknown real coupling matrix. In the resulting protocol, two crossings detect nonzero conversion, but do not determine its probability. Three recover the probability with a uniform error bound through zero coupling, although one diagonal parameter itself becomes unidentifiable there. If the calibrated crossing coordinates have absolute error at most \(\rho\), the worst-case conversion-probability error from three crossings, and the probability scale detectable by two, are both of order \(\lambda^2\rho\) for small \(\rho\), with \(\lambda\) the interaction strength. For any fixed number of channels with nonvanishing star anchors, exactly the number of real coupling parameters of physical same-energy crossings suffice for uniform stable recovery, including signed loops through zero; fewer scalar smooth crossing observations fail even under deterministic adaptation. In three channels six carefully selected crossings suffice, although the two-row six-crossing design loses uniform stability. The loop-product scattering estimate has sharp error of order \(\lambda^3\rho\). A different finite grid now gives stable full recovery for any known positive spanning-tree gauge, with zero direct swept-channel edges allowed. The determinant polynomial is irreducible by connectivity and the differential is injective even at missing non-tree edges. This also estimates genuine longer-loop scattering products. For the general anchored tree, almost every fixed high-detuning menu of $n(n+1)-1$ crossings is uniformly stable at weak coupling, so the count is quadratic rather than exponential in the number of channels. For any anchored tree, exactly $n(n+1)/2$ physical scalar crossings in a randomly translated menu suffice for arbitrary prescribed uniform recovery confidence at sufficiently weak nonzero coupling, with sharp bounded-error scaling on the successful event. Fewer analytic scalar crossings give zero exact recovery probability under a continuous prior even with private randomized feedback. The distinction between fixed-menu uniform and high-confidence randomized recovery is essential. For arbitrary anchored trees we now obtain deterministic stable physical recovery with exactly $n(n+1)/2$ adaptive crossings at weak nonzero coupling if the swept channel can change between stages. A finite family of signed-resolvent charts on connected prefixes avoids all cancellation, with unused channels suppressed by finite detunings and exact-root fitting. For the specified three-channel positive-chain rectangle we also show that every translated six-tag stencil in the earlier family admits exact regular aliases, yet a different predetermined six-tag endpoint menu is globally stable, attaining the dimension count. The corresponding fixed-label theorem for arbitrary trees remains open. The finite-box analysis keeps the full operator, without a partial-wave approximation.
For the limiting rational scalar oracle on any anchored tree, a deterministic adaptive moving-base procedure now attains exactly the dimension count $D$, including exact base excitations that vanish. This noiseless result does not transfer by itself to stable actual nonzero-coupling data.
\end{abstract}

\section{Why use crossings?}
The coupled-channel finite-volume ambiguity is well established \cite{bcj}. D\"oring et al.\ explicitly propose channel-selective twists and solve three same-energy secular equations in finite volume \cite{doring}; neither that idea nor the count three is claimed here. The point is to prove a quantitative separation between detecting and estimating conversion for an actual, specified local operator, with simultaneous control of spectral branches and the limit of vanishing coupling. In two channels the probability is the target, not a channel-basis-dependent off-diagonal sign. Three channels add a rephasing-invariant loop product and a different recovery question.

Fix a centered cube \(\Omega=(-L/2,L/2)^3\), equal masses and thresholds, and units with free Hamiltonian \(-\Delta\). The known real smooth radial function \(W\ge0\) vanishes outside \(|x|<R<L/2\) and has cube average one. The actual Hamiltonian is
\[
 H_{\theta}=\mathrm{diag}(-\Delta_{\theta_1},-\Delta_{\theta_2})
   +\lambda W(x)A,\qquad
 A=\begin{pmatrix} a&c\\ c&b\end{pmatrix},\qquad d=c^2 .
\]
The \(x_1\) boundary phases are independently set to \(\theta_i\); the other two directions are periodic. The free quasiperiodic domains are self-adjoint; the Hermitian perturbation is bounded. The physical interaction vanishes near all seams, so varying the two phases does not require the interior matrix \(A\) to commute with them. The fixed periodic gauge conjugates the potential by the diagonal phase multipliers and changes the free kinetic terms accordingly. This is a two-component box model, not a claim about achievable constituent-field twists in a microscopic theory.

The prior is a fixed compact rectangular box in \((a,b,d)\) with \(d\in[0,D]\), \(D>0\), and nonempty intervals in \(a,b\). Sign reversal of \(c\) is an exact channel rephasing, so use \(c=\sqrt d\). The target energy is \(E_*=k^2\), \(0<kL<\pi\). Define detuning coordinates by \(\theta_i=L\sqrt{E_*-\lambda y_i}\). For three fixed values \(u_1<u_2<u_3\) chosen strictly above the prior for \(a\), hold \(y_1=u_j\) and locate the \(y_2\)-intercept \(r_j\) of the specified physical eigenbranch at \(E_*\). The data are these crossings, not three untuned spectra or a freely assignable matrix of secular coefficients.

\section{Exact branch construction}
In the periodic gauge project with \(P\) onto the two constant plane waves, and put \(Q=1-P\). At \(\lambda=0\) both constant modes have energy \(E_*\), while every \(Q\) mode has a strictly higher energy: the nearest competing longitudinal momentum has magnitude \((2\pi-kL)/L>k\), and a nonzero transverse component also gives a gap. Thus on bounded detunings the \(Q\) gap is uniform for small \(\lambda\). Let \(V_\theta\) denote the gauged matrix multiplication \(W A\). The exact Schur complement of \(H_\theta-E_*\), divided by \(\lambda\), is
\[
 G=\lambda^{-1}P(H_\theta-E_*)P
   -\lambda P V_\theta Q [Q(H_\theta-E_*)Q]^{-1}Q V_\theta P .
\]
Its first term has diagonals \(a-y_1,b-y_2\); its off-diagonal is \(c\) times the \(W\)-weighted overlap of two small relative gauge phases, \(1+O(\lambda)\). Hence \(G=A-\mathrm{diag}(y_1,y_2)+O(\lambda)\) uniformly on bounded sets, with the same estimate after any fixed number of parameter derivatives on compact subdomains. Indeed the free \(Q\) resolvent is a diagonal Fourier multiplier with denominators uniformly separated from zero and of quadratic growth; the phase derivatives are bounded multipliers on the cube, and derivatives of the shifted kinetic terms have at most first order in momentum. A norm-convergent resolvent Neumann series gives these estimates and analytic dependence locally. Under \(c\mapsto-c\) the complement is conjugated by \(\mathrm{diag}(1,-1)\); thus its determinant and its continued root are even analytic in \(c\). Bounds on each fixed number of derivatives in \(d\) follow locally at zero from the even power series and on compact positive \(d\) by ordinary differentiation.

At \(\lambda=0\), writing \(t_j=u_j-a>0\), the solution is \(r_j^0=b+d/t_j\). The \(y_2\)-derivative of the determinant is \(t_j\), and at the root the other eigenvalue of \(G\) is \(-t_j-d/t_j\). The uniform implicit function theorem on the compact prior gives a unique exact root \(r_j=r_j^0+O(\lambda)\) in a small neighborhood of the nominal intercept for each parameter, with uniform derivative estimates. This zero is a simple eigenvalue of the full box; in physical units the nearby branch is the upper of the two low branches. The crossing can be located without knowledge of the nominal intercept: choose bounded \(y_2\) endpoints below and above all nominal intercepts. At the lower endpoint the largest eigenvalue of \(G\) is positive, and at the upper it is negative. One can require \(\partial_{y_2}\det G>0\) across the whole bracket, since the limiting derivative is independent of \(y_2\); the corresponding zero is the only crossing there.

Near the root, the actual eigenvalue slope in \(y_2\) is
\[
 -\lambda\frac{t_j^2}{t_j^2+d}+O(\lambda^2).
\]
Use the unscaled Schur matrix at the variable spectral parameter \(E\). Its derivative in \(E\) is \(-I\) minus a positive semidefinite resolvent-square term of order \(\lambda^2\), its \(y_2\) derivative is \(-\lambda|2\rangle\langle2|+O(\lambda^2)\), and its limiting normalized null vector is proportional to \((c/t_j,1)\). Thus when energy errors resolve the crossing neighborhood and branch, energy accuracy \(\delta_E\) permits a detuning error \(O(\delta_E/\lambda)\). Angle accuracy \(\delta_\theta\) likewise gives \(O(\delta_\theta/\lambda)\). Below we state minimax rates for explicit errors on the intercepts, not for arbitrary spectral experiments.

\section{What two and three crossings distinguish}
\begin{theorem}
For sufficiently small positive \(\lambda\), the vector of three exact intercepts is uniformly comparable, in norm of differences, to
\begin{equation}\label{eq:M}
 |b-b'|+|d-d'|+\min(d,d')\,|a-a'|.
\end{equation}
The infinite-volume \(s\)-wave conversion probability is recovered with worst-case absolute error of order \(\lambda^2\rho\) for small deterministic sup-norm intercept error \(\rho\). Any two of these intercepts detect nonzero conversion without noise, but any prescribed two fail to determine its probability in a neighborhood of an interior point with \(d>0\). With intercept error \(\rho\), the two-intercept detection threshold is of order \(\lambda^2\rho\), in conversion probability.
\end{theorem}

\paragraph{Stability at the degenerate boundary.}
For \(\lambda=0\), differences \(D_i=r_1^0-r_i^0\), \(i=2,3\), are positive multiples of \(d\), with factors uniformly bounded above and below. For positive \(d\),
\[
 \frac{D_2}{D_3}
  =\frac{u_2-u_1}{u_3-u_1}\frac{u_3-a}{u_2-a}.
\]
Its derivative in \(a\) is bounded away from zero. Subtracting the ratios at two points and multiplying by \(\min(d,d')\) bounds the last term of \eqref{eq:M} by a constant times the data difference. When one \(d\) vanishes that bound is immediate. In \(D_3=d g_3(a)\), change \(a\) at the point with smaller \(d\), then change \(d\) at fixed \(a\); \(g_3\) is positive and Lipschitz. This recovers the bound on \(|d-d'|\). A single component yields the bound on \(|b-b'|\). The reverse comparison follows by the same path. No inverse for \(a\) alone is asserted at \(d=0\).

Write \(r_j=r_j^0+e_j\). The implicit function theorem and Schur estimates give \(e_j=O(\lambda)\) in \(C^2(a,b,d)\). When \(d=0\), the exact channel-2 crossing does not depend on \(a\) or \(u_j\): the diagonal channels decouple and the channel-1 eigenvalue stays strictly below the crossing. Thus \(\partial_a e_j=O(\lambda d)\), while \(\partial_b e_j,\partial_d e_j=O(\lambda)\). Change \(a\) at the smaller \(d\) and the other variables at fixed \(a\); the perturbation of any forward difference is bounded by a constant times \(\lambda\) times \eqref{eq:M}. Absorb it into the comparison for \(\lambda=0\).

\paragraph{Relation to the scattering probability.}
On \(\mathbb R^3\) with the same radial interaction, the regular \(s\)-wave matrix solution obeys
\[
 Y(r)=\frac{\sin kr}{k}I+
   \frac{\lambda}{k}\int_0^r\sin(k(r-s))W(s)A\,Y(s)\,ds.
\]
Write the external solution as \((e^{ikr}F_- -e^{-ikr}F_+)/(2ik)\), with
\(F_\pm=I+\lambda\int e^{\pm iks}W(s)A\,Y(s)\,ds\).
Incoming normalization at equal velocities gives \(S_0=F_-F_+^{-1}\). Expanding the Volterra solution shows that \(S_0=I-i\lambda B A+O(\lambda^2)\), where
\(B=2k^{-1}\int W(s)\sin^2(ks)\,ds>0\).
The off-diagonal is odd analytic in \(c\) and has a factor \(\lambda\). Consequently
\[
 \mathcal P=|(S_0)_{12}|^2=\lambda^2d\,[B^2+O(\lambda)],
\]
where the bracket estimate and its first \(a,b,d\) derivatives are uniform. This bounds \(|\mathcal P-\mathcal P'|\) by a constant times \(\lambda^2\) times \eqref{eq:M}. Selecting any model compatible with the noisy record gives the upper risk bound. For the matching lower bound keep \(a,b\) fixed, change an interior \(d\) by a sufficiently small constant times \(\rho\), and take the midpoint of the two exact records as the adversarial observation. Both models are then compatible and their probabilities differ by at least a constant times \(\lambda^2\rho\).

\paragraph{Two-root detection and ambiguity.}
For distinct \(u_i,u_j\), the crossing difference is \(d[(u_i-a)^{-1}-(u_j-a)^{-1}+O(\lambda)]\), since the two corrections agree exactly at \(d=0\). The coefficient is uniformly separated from zero, giving detection for \(d>C\rho\). Against \(d=0\), fixed \(a,b\) and \(d\) a sufficiently small multiple of \(\rho\) give overlapping noisy records; this proves the matching probability scale. For ambiguity at a fixed interior point with \(d>0\), the two-by-two derivative in \(a,b\) has rows \((d/t_i^2,1),(d/t_j^2,1)\) at \(\lambda=0\), with nonzero determinant. The exact implicit function theorem therefore produces a curve varying \(d\) and adjusting \(a,b\) at fixed true two-root data. Along that curve \(da/dd,db/dd\) remain bounded for small \(\lambda\) at the witness, whereas \(d\mathcal P/dd=\lambda^2[B^2+O(\lambda)]>0\). This is a two-intercept result in the declared protocol, not a lower bound on arbitrary pairs of full spectra.

\paragraph{Exact deterministic screening rule.}
At zero conversion, the three coordinates coincide in the compact interval \(I_\lambda\) of possible channel-2 intercepts as \(b\) varies. It is an interval by continuity. For every true record the middle coordinate lies between the two outer readings, by the fixed sign of each difference established above. With extreme values \(r_{\max},r_{\min}\), put \(s=r_{\max}-r_{\min}\) and \(m=(r_{\max}+r_{\min})/2\). The record's distance in maximum norm from the no-conversion set is exactly
\[
 s/2+\mathrm{dist}(m,I_\lambda),
\]
since the maximum distance to a common intercept \(v\) is \(s/2+|m-v|\). This is unchanged if the middle coordinate is omitted. A given true record and the null yield disjoint sets of observations with absolute error at most \(\rho\) on each arm precisely when this distance exceeds \(2\rho\). In particular, for midpoints inside \(I_\lambda\), the exact condition is a spread greater than \(4\rho\). The third crossing does not improve guaranteed screening; it changes what can be estimated.

\section{A signed loop with three channels}
With two real channels there is no rephasing-invariant sign of a single off-diagonal coupling. With three, a product around the triangle is invariant under diagonal channel sign changes. We ask whether genuine one-energy box spectra can resolve that information, including the limit in which the loop closes through a vanishing bond.

Keep the same cube, known radial profile, energy \(E_*\), equal thresholds and independently controllable twists, now on three components. Take
\[
 H_\theta=\operatorname{diag}(-\Delta_{\theta_1},-\Delta_{\theta_2},-\Delta_{\theta_3})+\lambda W A,
 \qquad
 A=\begin{pmatrix}a&h&p\\h&b&q\\p&q&c\end{pmatrix}.
\]
Two edges \(p,q\) have absolute magnitudes bounded below by a fixed \(\alpha>0\). Choose the channel sign gauge \(p,q>0\); the remaining signed \(h\) is allowed to pass through zero. The prior is a compact rectangle with \(p,q\in[\alpha,M]\), \(h\in[-H,H]\), \(H>0\), and bounded diagonal intervals, all of nonempty interior. The invariant loop product is \(hpq\); this gauge fixing uses two nonzero edges, not three. No conclusion is imposed for other vanishing-edge patterns without such a spanning tree. The unknowns are the six real entries in this gauge.

For \(u,v\) large enough relative to the fixed prior, set \(y_1=u,y_2=v\) and locate the upper eigenbranch's \(E_*\)-crossing in \(y_3=r(u,v)\). At zero interaction in the scaled Schur complement, the first two channel coordinates form a uniformly negative block and
\begin{equation}\label{eq:3cross}
 r^0(u,v)=c+\frac{p^2(v-b)+q^2(u-a)+2hpq}
                       {(u-a)(v-b)-h^2}.
\end{equation}
The exact crossings exist and \(r=r^0+O(\lambda)\) in the \(C^1\) norm on the prior. Indeed the three constant plane-wave modes are separated from all other modes by the same fixed free gap as in Section 2. The exact Schur complement divided by \(\lambda\) has first term \(A-\operatorname{diag}(u,v,y_3)+O(\lambda)\); its bounded resolvent correction and parameter derivatives have the same control as in Section 2. The fixed first-two block is negative definite uniformly, hence remains so for sufficiently small \(\lambda\). A second Schur reduction to the third component is affine in \(y_3\) at \(\lambda=0\) with derivative \(-1\). The uniform implicit function theorem and this derivative on a fixed bracket give a unique simple crossing with two lower eigenvalues, and the \(C^1\) assertion. This is an actual local operator and no partial-wave secular approximation. The exact energy slope stays bounded in magnitude above and below by constant multiples of \(\lambda\): the normalized limiting null vector has third component bounded away from zero on the compact bracket; applying the variable-energy Schur derivative of Section 2 gives the assertion. Sup-norm errors in the recorded detuning coordinates can thus be treated as \(\rho\), with resolved-branch energy errors of order \(\lambda\rho\).

\begin{theorem}[Seven crossings identify the signed loop]
There is a fixed seven-crossing menu with two distinct \(u\)-rows of three different \(v\) values each and a seventh point at a third distinct \(u\), such that, for all sufficiently small positive \(\lambda\), the exact seven-coordinate map is bi-Lipschitz on the prior with constants independent of \(\lambda\). The signed \(h\) and the invariant \(hpq\) are stably reconstructible even at \(h=0\), with sharp error order \(\rho\) from deterministic sup-norm intercept error \(\rho\). The sign of a nonzero loop is uniformly detectable above a constant times this error scale. The two-row six-crossing menu itself has no inverse with constants uniform as \(\lambda\downarrow0\), even on the interior where \(h\ne0\). Seven is sufficient for this specific design; Section 5 gives a different dimension-optimal six-crossing design.
\end{theorem}

\paragraph{The seven-coordinate inverse.}
Write \(t_i=(u_i-a)^{-1}\), with \(u_1<u_2<u_3\) chosen so large that \(L_i=q+hp t_i\) is bounded below by \(\alpha/2\). First eliminating channel 1 in \eqref{eq:3cross} gives
\[
 B_i=b+h^2t_i,\qquad C_i=c+p^2t_i,\qquad L_i=q+hp t_i,\qquad
 r^0(u_i,v)=C_i+\frac{L_i^2}{v-B_i}.
\]
For \(i=1,2\), three distinct \(v\)'s above a common upper bound for \(B_i\) recover \((B_i,C_i,L_i^2)\) by exactly the rational three-point reconstruction of Section 3. Since \(L_i\ge\alpha/2\), the positive square root is uniformly Lipschitz; each recovered matrix
\[
 M_i=\begin{pmatrix}B_i&L_i\\ L_i&C_i\end{pmatrix}
\]
has error bounded linearly by the row data error. The key joint relation is
\begin{equation}
 G=M_1-M_2=(t_1-t_2)\binom hp(h\ \ p),
 \qquad M_3=M_2-\gamma(a)G,
 \qquad
 \gamma(a)=\frac{u_3-u_2}{u_2-u_1}\frac{u_1-a}{u_3-a}.
\label{eq:matrixdiff}
\end{equation}
The function \(\gamma\) is strictly decreasing: its derivative is \(-(u_3-u_2)(u_3-u_1)/[(u_2-u_1)(u_3-a)^2]\), bounded in magnitude away from zero on the prior. In particular \(G_{22}=p^2(t_1-t_2)\) is uniformly positive, and \(|G_{12}/G_{22}|=|h/p|\le H/\alpha\).

Let \(B,L,C\) denote entries of \(M_2-\gamma G\). The last crossing is at a prescribed \(v_*\) and equals \(F(\gamma)=C+L^2/(v_*-B)\). Its derivative is
\begin{equation}
 F'(\gamma)=-G_{22}-\frac{2LG_{12}}{v_*-B}
                       -\frac{L^2G_{11}}{(v_*-B)^2}
 =-G_{22}\left(1+\frac{h}{p}\frac{L}{v_*-B}\right)^2 .
\label{eq:monotone}
\end{equation}
Choose \(v_*\) large enough that \(v_*-B\) is uniformly positive and the last absolute ratio term is at most \(1/2\). The entries of hypothetical \(M_2-\gamma(a')G\) for every prior \(a'\) and actual \(M_2,G\) are bounded by compactness; thus the choice is valid throughout the comparison, not just at the actual solution. Equation \eqref{eq:monotone} bounds \(|F'|\ge G_{22}/4>0\) uniformly. The seventh reading therefore anchors \(a\). More precisely compare two true data sets: first control their \(M_1,M_2\) and \(G\) by the six readings, then use the uniform Lipschitz dependence of \(F\) on \(M_2,G\) at fixed \(a\) and its strict slope in \(a\) to control \(|a-a'|\) by the full seven reading differences. All bounds are on compact sets away from poles, so this is a global inverse comparison.

Finally recover
\[
 p=\sqrt{G_{22}/(t_1-t_2)},\qquad
 h=G_{12}/[p(t_1-t_2)],
\]
and \(b=B_2-h^2t_2,\ q=L_2-hp t_2,\ c=C_2-p^2t_2\). These formulas are Lipschitz across \(h=0\), since the denominators are uniformly positive. The forward map is Lipschitz on the compact rectangle. This proves the bi-Lipschitz property at zero scaled coupling. The exact finite-box map differs by \(O(\lambda)\) in \(C^1\); since the parameter box is convex, the error in any forward difference is at most \(C\lambda\) times the parameter difference, so it can be absorbed in the comparison for the limiting inverse. This also proves uniform stability for the physical operator without approximating its recorded roots by the limiting formula at finite \(\lambda\). One may fit the exact forward map within the specified error bounds.

\paragraph{The six-point obstruction and the error threshold.}
For the first two rows, fix \(M_2,G\) from any interior parameters. Vary \(a\) in a small fixed interval, reconstruct \(h,p,b,q,c\) via the preceding formulas, and obtain exactly the same two row functions at \(\lambda=0\). All constraints persist locally by continuity. This is a nonconstant curve: \(p^2=G_{22}/(t_1-t_2)\) varies strictly with \(a\). It leaves the seven-point inverse possible but defeats a uniform six-point inverse. Along this curve at positive \(\lambda\), the exact six-root map has derivative \(O(\lambda)\). Thus changes of size a sufficiently small constant times \(\min(1,\rho/\lambda)\) have overlapping noisy records. The worst parameter error from these six readings is at least of this order, whereas the seven-reading error is \(O(\rho)\). No assertion of exact six-root alias at finite coupling is made.

For the seven readings, fixed other parameters and choices \(h=\pm c_0\rho\), or a comparison with \(h=0\), give overlapping records for sufficiently small \(c_0\) by the bounded forward derivative. Therefore the worst-case error for \(h\) and \(hpq\) is \(\Theta(\rho)\), and strict sign certification requires a constant-order multiple of \(\rho\) near zero, matching the inverse comparison. These are fixed coupling-gauge statements: changing all signs by a diagonal channel rephasing changes the individual edge signs but not their loop product.

\subsection{Relation to physical scattering in three channels}
The radial Volterra equation at \(E_*=k^2\) in Section 3 holds unchanged for three components and gives \(S_0=I-i\lambda B A+O(\lambda^2)\) with the same scalar \(B>0\) and uniform first parameter derivatives of the remainder. This is exact infinite-volume scattering of the same known profile. The pair-conversion probabilities are consequently recoverable with absolute error \(O(\lambda^2\rho)\) from seven crossings. For each of the two anchored edges this order is a lower bound at interior parameters by varying its magnitude by order \(\rho\). For the six-point two-row menu, varying \(p^2\) along the preceding fiber instead yields a lower bound of order \(\lambda^2\min(1,\rho/\lambda)\) on the corresponding pair-probability error: its derivative along the fiber is nonzero at Born order and remains so at small \(\lambda\).

In addition the rephasing-invariant scattering product
\[
 \mathcal J=\operatorname{Im}[(S_0)_{12}(S_0)_{23}(S_0)_{31}]
          =\lambda^3 B^3 hpq+O(\lambda^4)
\]
has uniform first-derivative control of the remainder, hence a sharp worst-case absolute error of order \(\lambda^3\rho\) (vary \(h\) near an interior anchor to get the lower bound). This product is invariant under diagonal similarity of the channel basis. The leading expression does not imply an exact zero of a scattering element when \(h=0\): indirect transitions through the third channel are possible. Nor is the sign of the full finite-coupling imaginary product necessarily the sign of \(h\) at arbitrarily small \(h\). The uniform inverse estimates the actual matrix and hence this product, distinct from recovering an unphysical single-edge sign in a two-channel system. The seven-crossing result quantifies a loop-information gain from channel-specific controls in the local weak model, not a claim of general multichannel spectral tomography with arbitrary profiles.
\section{The exact count for a star-anchored multichannel box}
A different menu removes the apparent need for seven observations in the three-channel problem, and extends the conclusion to any fixed number of channels. The key is to vary all the anchored detuning coordinates jointly. The closely related algebraic problem of inferring a matrix from principal minors is well developed \cite{BU}. Here the data are scalar eigenbranch crossings of the actual local box, not principal minors or freely specified matrix entries.

Fix $n\ge2$, let $d=n-1$, and retain the same cube, target energy, known profile, and independent channel twists. In the corresponding $n$-component operator write
\[
 A=\begin{pmatrix}B & z\\z^T & c\end{pmatrix},\qquad
 B=B^T\in\mathbb R^{d\times d},\quad z\in[\alpha,M]^d,\quad \alpha>0.
\]
The bounds on $B$ and $c$ are fixed closed intervals with nonempty interior, and $M>\alpha$. The positive $z_i$ fix the diagonal sign gauge using the edges incident on channel $n$. All other off-diagonal entries may change sign or vanish. The number of real free parameters is $D=n(n+1)/2$.

\begin{theorem}[Dimension-optimal crossing menu]\label{thm:optimal}
For every fixed $n$ and prior as above there is a single preassigned menu of exactly $D$ physical same-energy crossings of the highest low-energy branch, in the last detuning $y_n$. For all sufficiently small $\lambda>0$ the exact data map is bi-Lipschitz on the entire prior, with constants independent of $\lambda$. In the interior, the worst-case parameter error for this menu and additive absolute intercept error $\rho$ is of order $\rho$ for small $\rho$.

No deterministic protocol of fewer than $D$ scalar, uniquely specified smooth crossing measurements in this box family can recover every coupling even at zero error, including protocols choosing their next crossing adaptively from previous exact outputs. In particular six, not seven, is the minimum for full calibrated three-channel recovery with two fixed nonzero star anchors. This is not a lower bound on a measurement that returns an entire spectrum at once.
\end{theorem}

\paragraph{A positive reciprocal-detuning stencil.}
Choose a small positive number $\tau$, fixed independently of $\lambda$, and set $y_i=1/(\tau x_i)$ for $1\le i\le d$. Choose the set of $D$ nodes
\begin{equation}\label{eq:stencil}
 \mathcal X=\{\boldsymbol 1\}
 \cup\{\boldsymbol 1+e_i,\boldsymbol 1+2e_i:1\le i\le d\}
 \cup\{\boldsymbol 1+e_i+e_j:1\le i<j\le d\}.
\end{equation}
All detunings are finite and positive (all $x_i\in[1,3]$); no zero detuning reciprocal or infinitely large physical momentum is required. Fix $\tau$ small enough that $Y-B\succ0$ uniformly, where $Y=\operatorname{diag}(y_1,\ldots,y_d)$. The limiting scaled Schur crossing is
\[
 r^0(x)=c+ z^T(Y-B)^{-1}z.
\]
Put $X=\operatorname{diag}(x_i)$. A Neumann expansion gives, uniformly at all stencil points,
\begin{equation}\label{eq:quadread}
 r^0(x)=c+\tau\sum_i z_i^2 x_i+\tau^2\left(\sum_i z_i^2 B_{ii}x_i^2+
 2\sum_{i<j}z_i z_j B_{ij}x_ix_j\right)+O(\tau^3).
\end{equation}
The remainder is also $O(\tau^3)$ in parameter $C^1$ norm on the compact box: indeed the matrix inverse equals $\tau X^{1/2}(I-\tau X^{1/2} B X^{1/2})^{-1}X^{1/2}$. The geometric series and its differentiated series converge in norm uniformly as $\tau\|X^{1/2} B X^{1/2}\|\le 1/2$. Differences of remainders therefore satisfy a uniform Lipschitz bound of order $\tau^3$ times parameter distance.

Evaluating a total-degree-two polynomial at \eqref{eq:stencil} is an invertible linear map. After shifting the variables by $\boldsymbol 1$, the central value gives the constant, the two single-coordinate increments give the linear and square terms, and the mixed pair differences give the cross terms. Shift the recovered coefficients back to the original monomials. Apply this fixed linear interpolation to the data, then divide degree-one coefficients by $\tau$ and degree-two coefficients by $\tau^2$. The resulting scaled coefficient map $F_\tau$ differs in $C^1$ by $O(\tau)$ from
\[
 F(A)=(c,(z_i^2)_i,(z_i^2 B_{ii})_i,(2z_i z_j B_{ij})_{i<j}).
\]
This target map is globally bi-Lipschitz on the parameter box: recover each $z_i$ by the positive square root, and recover each $B_{ij}$ by division by the appropriate positive anchored product. Uniform lower bounds for the denominators, and upper bounds for all entries, give a common inverse comparison constant, including at $B_{ij}=0$. Convexity of the original parameter box converts the $C^1$ remainder bound into a secant bound, so sufficiently small fixed $\tau$ preserves the lower comparison. The interpolation and rescaling map has finite norm (depending on $n,\tau$), hence the untransformed limiting crossing data map is itself bi-Lipschitz.

\paragraph{Actual box crossings.}
For each fixed stencil detuning, use exactly the spectral projection and periodic gauge of Section 2, now with $n$ constant modes. Their free gap to all other modes is the same strictly positive gap. For sufficiently small $\lambda$ all prescribed twists $\theta_i=L\sqrt{E_* -\lambda y_i}$ remain real strictly between $0$ and $\pi$. As before the scaled exact $n$-dimensional Schur matrix equals $A-\operatorname{diag}(y)$ plus an $O(\lambda)$ perturbation in $C^1$ on the compact parameter/detuning bracket. This follows from the uniformly gapped $Q$-resolvent and the bounded gauged potential; finite $n$ only changes constants. The first $d$ block remains negative definite. Elimination of it leaves a scalar with leading part $r^0(x)-y_n$, derivative $-1$. Its unique simple zero inside a common fixed bracket gives the highest of the $n$ low-energy eigenbranches. The normalized limiting null vector proportional to $((Y-B)^{-1}z,1)$ has last component uniformly bounded away from zero, so the energy derivative in $y_n$ has magnitude $\Theta(\lambda)$, just as before. The implicit function theorem yields physical roots $r=r^0+O(\lambda)$ in parameter $C^1$. Absorbing the perturbation in the limiting secant bound proves the uniform bi-Lipschitz result. The permissible small-$\lambda$ threshold and conditioning constants depend on the already fixed $\tau$, dimension, and prior; no uniform high-dimensional or simultaneous $\tau\downarrow0$ claim is made.

Fitting the exact physical map to the noisy data (or minimizing the maximum residual on the compact prior) gives error $O(\rho)$. Two interior parameter values differing by a sufficiently small constant times $\rho$ have overlapping bounded-error records by the uniform forward derivative, giving the matching lower risk for this menu. The method does not insert truncated-formula systematic bias at nonzero $\lambda$; the expansion constructs the design while the estimator uses exact roots.

\paragraph{Why fewer scalar crossings cannot suffice.}
On the open interior of the gauge-fixed $D$-dimensional parameter box, every prescribed smooth simple-crossing coordinate is a smooth real-valued function of the parameters locally. For a deterministic adaptive policy, the next chosen measurement is fixed on any fixed preceding transcript fiber. Start with an open interior patch. At the next step, if the chosen function has nonzero differential at some point of the current smooth positive-dimensional patch, choose its value there and keep a small regular level-set patch of dimension one less by the implicit function theorem. Otherwise its differential vanishes everywhere on a connected patch, so the output is constant and the patch is unchanged. This uses fixed measurement functions on each fiber, not continuity of the adaptive policy itself. Inductively after fewer than $D$ such scalar measurements a transcript has a nonempty positive-dimensional patch, giving two different gauge-fixed couplings with identical data. An early stopping decision is also fixed by the transcript and cannot break the ambiguity. This establishes deterministic exact nonidentifiability in the stated smooth-coordinate measurement class without a restriction to the stencil. Section~\ref{sec:polycount} extends the exact count converse to measurable randomized protocols with analytic scalar settings; nonsmooth branch-selection data are not covered.

\paragraph{Physical meaning of complete recovery.}
For the same radial infinite-volume scattering problem the Volterra equation of Section 3, now with $n$ components, gives $S_0(A)=I-i\lambda b_* A+O(\lambda^2)$ with $b_*>0$ the previous scalar Born factor. (The lower-case $b_*$ avoids confusion with the matrix block $B$.) The bound holds in parameter $C^1$ by the bounded radial integral operator on the support and its convergent differentiated Neumann series. Thus in the fixed star gauge the matrix map itself is bi-Lipschitz with scale $\lambda$ for small $\lambda$, and the full physical scattering matrix is recoverable from the optimal menu with sharp worst-case error $\Theta(\lambda\rho)$ in any fixed finite-dimensional matrix norm. In particular the exact-data dimension converse also applies to recovery of that matrix in this gauge. An edge pair-conversion probability has upper error $O(\lambda^2\rho)$, sharp at fixed nonzero interior edge, and any triangle product with two anchored edges has imaginary part $\lambda^3 b_*^3 z_i z_j B_{ij}+O(\lambda^4)$ with uniform first parameter derivatives and sharp worst-case absolute error $\Theta(\lambda^3\rho)$ across $B_{ij}=0$ when that interval straddles zero. The determinant-minor ambiguity modulo diagonal signs is not removed as a gauge freedom. The new theorem assumes the star anchors are actually available and bounded below; Section~\ref{sec:tree} treats missing star edges using a larger menu under a connected-tree prior. Unknown profiles, extra thresholds, unrestricted spectra, and apparatus costs remain outside the model.

\section{Recovery without a star: any connected anchored tree}
\label{sec:tree}
The star assumption in Theorem~\ref{thm:optimal} permits a
dimension-optimal quadratic stencil, but is unnecessary for
stable recovery itself. A channel can be coupled to the swept
channel only through an indirect path. We now decide whether
all such couplings remain accessible to a fixed-root scalar
crossing protocol.

Fix the same $n$-component local box, $E_*$ and known radial
profile. Let $\mathcal T$ be any known spanning tree on the
labeled channels. On its $n-1$ edges fix the sign gauge
$A_{ij}\in[\alpha,M]$, $\alpha>0$. All other off-diagonal
entries may vary in fixed real compact intervals, including
through zero, and the diagonal has fixed compact intervals.
Take the parameter rectangle to have nonempty interior.
The tree need not contain all edges of the true support;
it only provides the guaranteed nonzero connectivity and
the gauge.

\begin{theorem}[Connected-tree recovery at one energy]
There is a preassigned menu of $3^{n-1}$ genuine scalar
crossings in one swept channel, whose exact data map is
bi-Lipschitz on the whole anchored-tree prior for sufficiently
small $\lambda>0$, with constants independent of $\lambda$.
For this menu, small absolute intercept error $\rho$ gives
sharp worst-case gauge-fixed coupling error $\Theta(\rho)$
and full infinite-volume scattering matrix error
$\Theta(\lambda\rho)$.

The $D=n(n+1)/2$ lower bound on the number of deterministic
smooth scalar crossings still holds. The upper count here
need not be minimal; the previous $D$-query star design
is retained if a star is available. In the fixed-root
high-detuning family, a component of the interaction support
disconnected from the swept channel is invisible even
to the entire scalar-crossing curve in these detunings.
No assumption of a direct coupling from every channel to the
swept channel is necessary for the new recovery theorem.
\end{theorem}

\begin{proof}
\textit{The actual physical interface.}
Keep the swept channel $n$. Split
$A=\left(\begin{smallmatrix}B&z\\z^T&c\end{smallmatrix}\right)$
and choose three distinct, sufficiently large fixed positive
detunings for each of the first $n-1$ channels, for instance
$K,K+1,K+2$ with $K>\sup\|B\|+1$ on the prior. Use their
Cartesian product $\mathcal Y$ as the menu. For every such
$Y=\operatorname{diag}(y_1,\ldots,y_{n-1})$,
$Y-B\succ I$ uniformly. The limiting last intercept is
\[
                      r_A^0(Y)=c+z^T(Y-B)^{-1}z.
\]
The same full-operator $P/Q$ Schur construction in Sections 2
and 5 gives the exact branch root with $C^1$ correction
$O(\lambda)$ uniformly in the prior. To recall why no direct
star edge is needed: at the limiting crossing the first
block $B-Y$ is strictly negative, eliminating it leaves
the scalar $r_A^0-y_n$ with derivative $-1$, and the kernel
vector is proportional to $((Y-B)^{-1}z,1)$. Its last
component is uniformly nonzero, even if some entries of
$z$ vanish. A fixed root bracket, small $\lambda$ and the
positive free gap to the other Fourier modes give one
simple highest low-energy crossing per setting, physical
twists $\theta_i=L\sqrt{E_* -\lambda y_i}$, and a resolved
energy slope of order $\lambda$. These facts also hold on
a small neighborhood of the prior. We prove stable
invertibility first for the limiting map, not for approximate
experimental data.

\textit{One rational function contains the principal-minor polynomial.}
Introduce the full multiaffine polynomial
\[
 P_A(y)=\det(\operatorname{diag}(y_1,\ldots,y_n)-A)
             =y_n p_A(y')-q_A(y'),\qquad y'=(y_1,\ldots,y_{n-1}).
\]
Here $p_A=\det(Y-B)$ is monic in the full product of its
variables and $q_A=c p_A+z^T\operatorname{adj}(Y-B)z$.
Both are multiaffine in $y'$, and $r_A^0=q_A/p_A$.
If $A$ has connected off-diagonal support, then $P_A$ is
irreducible over $\mathbb R$. Indeed, each variable has
degree one, so in a putative factorization into nonconstant
factors the variables must partition between the factors.
The coefficient of $\prod_i y_i$ is one, so both factors
can be normalized to have leading product coefficient one.
For $i,j$ in different parts the coefficient of the product
omitting $y_i,y_j$ is then the product of the two
coefficients omitting $y_i$ and $y_j$ individually.
For the determinant these are $A_{ii}A_{jj}-A_{ij}^2$
and $(-A_{ii})(-A_{jj})$, respectively. It follows that
all cross-part $A_{ij}$ vanish, contrary to connectedness.
The argument also proves that the full polynomial of a
disconnected support factors by components. In particular,
for the connected prior $\gcd(p_A,q_A)=1$; a nonconstant
common factor would factor $P_A$.

If two limiting crossing maps agree on $\mathcal Y$, then
$q_A p_{A'}-q_{A'}p_A$ vanishes at every grid point.
Its degree is at most two in each variable, so repeated
one-variable quadratic interpolation makes it identically
zero. Coprimality implies $p_A\mid p_{A'}$, and the two
polynomials have the same leading product coefficient and
total degree $n-1$. Thus $p_A=p_{A'}$ and then $q_A=q_{A'}$.
The full determinant polynomials agree. Their coefficients
are precisely the signed principal minors of the original
matrices: coefficient of $\prod_{i\notin I}y_i$ equals
$(-1)^{|I|}\det A_I$. This extraction relies on the root
response of the physical branch, not on access to separately
measured principal minors.

\textit{Gauge-fixed uniqueness including absent edges.}
One- and two-vertex minors give every diagonal entry and
every squared off-diagonal entry, so the graphs and absolute
weights agree. On a chordless simple cycle of length at
least three, the principal minor on its vertices contains
the two directed cycle permutations, with coefficient
$2(-1)^{k-1}$ times the cycle product for length $k$.
All other terms consist of diagonal factors and disjoint
two-edge transpositions (the induced graph has no chords).
Therefore the signed cycle products agree. Any cycle
with a chord decomposes into two shorter cycles, whose
product contains the chord twice. In the ratio of the two
matrices' nonzero edge signs, this gives product one on
every cycle by induction. A spanning tree fixes all vertex
signs up to one common sign: here both matrices already
have the same positive edge signs on $\mathcal T$.
Applying the cycle property to each non-tree nonzero edge
and its tree path gives its sign agreement as well.
Zero edges already agree. Thus the matrices coincide.
This use of principal-minor sign recovery is consistent
with the established algebraic framework of \cite{BU};
the additional issue below is differential control for the
physical root data.

\textit{The derivative does not lose rank at zero non-tree edges.}
Let $\dot A$ be an arbitrary real symmetric infinitesimal
variation at a fixed matrix in the prior. If the derivative
of every grid intercept is zero, the multiaffine polynomial
combination $\dot q\,p-q\,\dot p$ vanishes identically by
the same quadratic interpolation. Coprimality gives
$p\mid\dot p$. The coefficient of the full product was
one independently of parameters, so $\dot p$ has smaller
total degree; $\dot p=0$, hence $\dot q=0$.
All principal-minor differentials therefore vanish.
The one- and two-vertex minors give $\dot A_{ii}=0$
and $\dot A_{ij}=0$ wherever $A_{ij}\ne0$.

For a missing edge $ij$, induct on the shortest path
distance $d(i,j)\ge2$ in the \emph{actual} connected
nonzero support. A shortest path on $d+1$ vertices has
no chord of that graph; otherwise the path would not
be shortest. All its diagonal and path-edge variations
are already zero. Each other pair of path vertices
apart from the two endpoints has support distance
at most its position difference, strictly less than $d$;
its variation is zero by induction. Consequently the
differential of the principal minor of these vertices
has only the endpoint-edge term left. For the path-ordered
tridiagonal submatrix this term is
\[
               2(-1)^d\dot A_{ij}\prod_{uv\ \text{on path}}A_{uv}.
\]
Indeed the cofactor deleting the first row and last
column (or its transpose) is triangular with exactly
the consecutive path edges as diagonal entries, and
the cofactor sign is $(-1)^d$. The product is nonzero.
Since the differential vanishes, $\dot A_{ij}=0$.
This closes the induction and proves an injective
differential on the entire prior, including where any
number of non-tree edges vanish. It is not an estimate
obtained by dividing by a potentially vanishing non-tree
edge.

\textit{Uniform secants and transfer to the exact roots.}
The limiting data map is smooth in an open neighborhood
of this compact prior. Its smallest singular value has a
strict positive minimum, by the preceding full-rank result.
Uniform continuity of its derivative along local small
segments yields a uniform local secant lower bound,
by subtracting the derivative at the first endpoint.
For pairs separated by at least the fixed local radius,
compactness and global injectivity give a positive
minimum of the secant ratio. A bounded derivative gives
the upper bound. Since the parameter rectangle is convex,
the uniform exact-root $C^1$ correction $O(\lambda)$
perturbs every secant by at most $C\lambda$ times the
parameter separation, even for pairs crossing a zero
non-tree edge. For sufficiently small $\lambda$ the
limiting bi-Lipschitz constants thus persist in the
exact physical data. An exact-map fit yields the stated
$O(\rho)$ upper risk, and two nearby interior matrices
separated by a small constant times $\rho$ give
overlapping noise boxes by the upper secant bound.
This is the same absolute deterministic error model.

The dimension argument of Section 5 uses only a
full-dimensional open prior, so it applies here without
change. The Born series of Section 3 likewise gives
$S_0(A)=I-i\lambda b_* A+O(\lambda^2)$ in $C^1$ on this
whole prior, with positive $b_*$. It follows globally
that $\|S_0(A)-S_0(A')\|\asymp\lambda\|A-A'\|$
in the chosen fixed tree gauge. Both the upper risk
and the lower indistinguishability pair transfer to
the full scattering matrix at order $\lambda\rho$.

If a support component is disconnected from channel $n$,
the exact physical local Hamiltonian in the independent
twists is block diagonal by components. At the chosen
high detunings the blocks not containing $n$ have strictly
negative limiting low-energy Schur matrices at $E_*$,
with their other modes uniformly gapped for small
$\lambda$. Thus their eigenbranches do not create the
swept upper crossing. Every root in this high-detuning
family depends only on the block containing $n$, even
at nonzero $\lambda$. This is the precise invisibility
obstruction for this one-root family, not for a protocol
allowed to sweep a different channel in each disconnected
component.
\end{proof}

\paragraph{Long loop and weak-anchor limitations.}
For a non-tree edge $ij$ with tree path of length $k-1$,
$k\ge3$, let $\mathcal C$ be the simple cycle formed
by that edge and the tree path. The gauge-invariant
physical product of scattering amplitudes around the
oriented cycle satisfies
\[
 \operatorname{Re}\left(i^k\prod_{uv\in\mathcal C}S_{0,uv}\right)
 =\lambda^k b_*^k A_{ij}\prod_{uv\in\text{tree path}}A_{uv}
     +O(\lambda^{k+1})
\]
with uniform parameter $C^1$ control by the same Born
series. Thus its estimation error is sharply of order
$\lambda^k\rho$ (vary $A_{ij}$ by order $\rho$ inside its
interval), including near zero direct coupling if that
interval crosses zero. At finite coupling this does not
identify an indirect transition with a zero amplitude.
This extends the earlier anchored triangle to a longer
path whose direct swept-channel edges may be absent.

The positive anchor floor is substantive for a uniform
inverse in a fixed tree sign gauge. For example let
$n=3$, tree edges $A_{12}=t>0$, $A_{23}=1$, and non-tree
edge $A_{13}=\pm b$ for fixed $b>0$, with equal diagonals
in the two worlds. Conjugating the positive-$b$ matrix by
$\operatorname{diag}(-1,1,1)$ flips $A_{12}$ and $A_{13}$.
It is exactly spectrally equivalent under every diagonal
twist, and it differs from the negative-$b$ matrix only
in the now small entry $A_{12}$. For the fixed high
detuning menu the simple roots are uniformly smooth
on a bounded neighborhood also allowing $-t$. The
two exact records therefore differ by $O(t)$ uniformly
at small $\lambda$, yet their matrices in the original
tree gauge differ by $2b$ in the non-tree entry.
The stability constants cannot be uniform as that anchor
floor tends to zero; this is not a statement about
a distance optimized over all channel rephasings.

\section{Quadratic measurement complexity and randomized exact recovery}
\label{sec:polycount}
The exponential Cartesian grid of Section~\ref{sec:tree}
is a concrete uniform design. But it is not necessary to
measure that grid in order to identify a connected-tree prior.
The analytic experiment-count principle is classical
(see Sontag \cite{sontag}); we use the actual rational
root family, remove two redundant dimensions in its
difference parameterization, and establish uniform
differential as well as global separation. The latter is
needed to transfer the limit to weak nonzero coupling
without losing noise stability.

\begin{theorem}[Quadratic query complexity on any anchored tree]
Let $D=n(n+1)/2$ and retain the fixed connected-tree prior
and single swept channel of Section~\ref{sec:tree}.
Choose any bounded open high-detuning box $\mathcal U$
in the first $n-1$ coordinates whose closure has
$Y-B\succ I$ uniformly throughout the prior.
For Lebesgue-almost every ordered menu with $2D-1$
points in $\mathcal U$, the limiting scalar intercepts
give an injective map with injective differential
throughout the whole prior. For each such fixed menu,
for all sufficiently small $\lambda>0$, the actual
physical scalar crossing map is uniformly bi-Lipschitz,
with sharp bounded-error risks as in Section~\ref{sec:tree}.
The menu and prior are fixed before $\lambda$ and before
the unknown true matrix. The good limiting menus form
an open set of full measure, so one can choose rational
detunings.

Conversely, for any measurable protocol of fewer than $D$
exact scalar readings, including private randomized
adaptive choices, suppose each fixed setting gives a
uniquely specified crossing coordinate real analytic
in the parameters on the open prior.
Then under the independent uniform prior on the interior
the probability of exact full coupling recovery is zero,
including the seed in the observed record. In particular
almost every parameter value has zero probability of
exact recovery over the seed. The same claim holds
for exact reconstruction of the full gauge-fixed scattering
matrix at sufficiently small nonzero coupling.

Thus the minimal count on the unrestricted anchored-tree
prior for uniform stable identification lies between
$D$ and $\min\{3^{n-1},2D-1\}$, with count $D$ in the
star case as previously constructed. The lower bound
for merely smooth deterministic protocols is still valid.
Here the randomized lower bound is exact-recovery only;
it is not a uniform approximate-risk lower bound, and
the generic upper count need not be optimal.
\end{theorem}

\begin{proof}
\textit{Global separation by quadratic-size menus.}
Put $d=n-1$ and $r_A^0(Y)=c+z^T(Y-B)^{-1}z$.
The preceding section proves that two distinct
gauge-fixed $A,A'$ have different rational functions
of $Y$, and that any nonzero symmetric tangent
$\dot A$ gives a nonidentically-zero directional
derivative as a rational function. These conclusions
were proved using polynomial identities and tree
connectivity; hence they hold on every open
$\mathcal U$ in the nonsingular high-detuning domain,
by polynomial uniqueness. They include parameters
with zero non-tree couplings. No genericity in the
physical matrix is required.

For any distinct pair $A=(B,z,c)$ and
$A'=(B',z',c')$, a common scalar shift of $c,c'$
does not affect the equality of their root data.
Also there is a known tree edge incident on the
swept node $n$; let $j_*$ be the other endpoint
and $s=z_{j_*}\ge\alpha$. Write
\[
 w=z/s,\qquad w'=z'/s,\qquad
 u=(c-c')/s^2.
\]
Then $w_{j_*}=1$ and the equality of the two roots
at a tag is exactly the vanishing of
\[
 f_{B,B',w,w',u}(Y)=
       u+w^T(Y-B)^{-1}w-(w')^T(Y-B')^{-1}w' .
\]
The parameters in this expression range over the
semialgebraic image of the prior pair with the diagonal
removed. It lies in a real coordinate space of dimension
\[
       2\frac{d(d+1)}2+(d-1)+d+1=2D-2.
\]
The coordinate map is rational since $s>0$.
For every tuple in this image $f$ is not identically
zero, because $s^2 f$ is the difference of two
distinct physical limiting root functions. Clearing
the positive denominators, the set of its zeros
inside $\mathcal U\subset\mathbb R^d$ is the
zero set of a nonzero polynomial and has
semialgebraic dimension at most $d-1$.

For an integer $M_0$ (the number of tags) form the incidence
set of normalized difference tuples and ordered menus
$(Y_1,\ldots,Y_{M_0})\in\mathcal U^{M_0}$ for which
$f(Y_i)=0$ at all tags. It is semialgebraic, with
every fiber over a difference tuple contained in
a Cartesian product of $M_0$ zero sets, of dimension
at most $M_0(d-1)$. The semialgebraic dimension
bound by base plus maximal fiber dimension
(following, for example, by a cylindrical cell decomposition
with the base coordinates first) gives total dimension at
most $2D-2+M_0(d-1)$. Projection onto the menu space
cannot increase semialgebraic dimension. For $M_0=2D-1$
this bound is strictly less than $M_0d$. A lower-dimensional
semialgebraic subset of Euclidean space is null, by
its decomposition into finitely many smooth cells.
Therefore almost every such menu separates
\emph{all} distinct matrix pairs simultaneously, not
just almost every matrix pair for each menu.
The exclusion of the diagonal matters, since the
difference polynomial on it would vanish identically.

\textit{Differential separation by the same menu.}
The limiting directional derivative is
\[
 \dot r=\dot c+2\dot z^T(Y-B)^{-1}z+
              z^T(Y-B)^{-1}\dot B(Y-B)^{-1}z .
\]
It does not depend on $c$. Restrict $\dot A$ to the
unit sphere in the $D$ real symmetric parameter
coordinates; the base consisting of $(B,z,\dot A)$
has semialgebraic dimension at most
$(D-1)+(D-1)=2D-2$. For every element of this base
the rational function $\dot r$ is nonzero as a
function of $Y$, by the missing-edge differential
argument in Section~\ref{sec:tree}. Clearing denominators
and forming its incidence set with $M_0$ tag points
gives the same upper dimension
$2D-2+M_0(d-1)$. The bad projected menus are
again null for $M_0=2D-1$.
Avoiding the union of the two bad sets gives injectivity
and immersion on the entire compact prior with one
menu. In particular even tangent vectors not
pointing into the prior at a boundary point are separated.

For every such fixed menu the compact-prior derivative
minimum and distant secant argument of the previous
section yield positive inverse-Lipschitz comparison
constants. Varying the tags slightly changes the
limiting map by uniformly small $C^1$ norm because
the denominator is bounded away from zero in
$\mathcal U$. The original parameter rectangle
is convex, so its global secant lower bound
persists for all sufficiently nearby tags.
Thus the good limiting menus are open and of
full measure; they contain rational choices.
For each chosen menu the physical Schur and
simple-root estimates apply uniformly on the
whole prior and give $C^1$ perturbation $O(\lambda)$.
This preserves the secant comparison for small
$\lambda$, just as before. We have proved a
quadratic bound on the number of physical
crossings, not a polynomial-time algorithm for
selecting a certified menu or uniform conditioning
as $n$ grows. The sharp $\Theta(\rho)$ coupling
and $\Theta(\lambda\rho)$ scattering risks follow
from fitting the exact data and the same interior
two-point lower bound. Estimation of the actual
long loop products also follows with the rate
already given in Section~\ref{sec:tree}.

\textit{Randomized exact-query converse.}
We give the conditional-measure argument because the
deterministic alias from Section 5 could depend on
the chosen seed and by itself is insufficient.
A probability law absolutely continuous in local
volume coordinates on a connected real-analytic
manifold of dimension $k\ge1$ is nonatomic.
For a real-analytic scalar function $g$ on that
manifold there are two possibilities. If it is constant,
conditioning on its reading leaves the law unchanged.
Otherwise the analytic critical set of $g$ is volume
null: in a connected atlas a nonconstant analytic
function cannot have vanishing differential on a set
of positive volume (in local coordinates at least
one nontrivial analytic derivative, whose zero set is
null). The regular part admits a countable cover
by analytic charts in which one coordinate is
$g$. After restricting to a disjoint measurable
partition subordinate to those charts, ordinary
change of variables and Fubini show that, for
almost every observed value, the conditional law
on each chart is absolutely continuous on a
regular level manifold of dimension $k-1$.
There is no need to choose a globally regular
value for the whole manifold.

The same fact applies to a countable mixture of
laws on connected analytic manifolds, all of
dimensions at least $k$: condition componentwise,
then disintegrate the component weights by their
observed scalar laws. Constant components contribute
atoms in the scalar law but retain their old
parameter dimension; nonconstant components have
absolutely continuous scalar laws by the charts.
For almost every observed scalar value the
remaining conditional law is such a mixture,
now of dimensions at least $k-1$. A regular
level chart is analytic, so the argument may
be iterated; a countable cover with measurable
restrictions is sufficient and does not assume
a finite or uniformly transverse fiber.

Fix any private seed and work with the resulting
measurable deterministic adaptive policy.
The initial uniform parameter law has dimension
$D$ in the open interior of the parameter rectangle
(the boundary is null). At each subsequent
fixed prefix the choice of the next setting is fixed.
Its scalar root, by the hypothesis in this theorem,
is analytic in the physical parameters and hence
on each connected analytic chart of the current
conditional law. Apply the preceding mixture argument
conditionally. More formally one can induct on the
number of permitted remaining queries: for a fixed
input mixture of chart densities with dimensions
strictly exceeding the remaining count, first
disintegrate along the fixed first function, then use
the inductive statement for the continuation at
almost every reply. With no remaining query
every candidate estimate is a fixed point, of
zero probability under every positive-dimensional
chart density. The tower property of regular
conditional probability proves zero success
probability for the original policy, also for
early stopping. This argument needs only
measurability of choices and estimators, not
continuity of the policy. The usual standard-Borel
disintegration applies to the finite-dimensional
parameter and scalar data; the continuation
is conditioned on a fixed actual prefix.

Every seed therefore gives zero prior-average
success, and independent randomization preserves
zero by integration. Tonelli implies success
probability zero over the seed for almost every
parameter value. The fixed-gauge $S_0$ map is
injective for small nonzero $\lambda$ by the
physical Born secant comparison; its exact
recovery would recover $A$, so the same lower
bound holds for $S_0$. The analytic premise
covers the stipulated physical high-detuning
simple-root family: in the periodic gauge the
bounded-resolvent Neumann series is locally
analytic in $A$ and detunings, and the root
is locally analytic by its nonzero derivative.
It also allows any other uniquely specified
analytic scalar crossing on the open prior.
It is not an assertion for a nonsmooth
parameter-dependent branch encoding, an
entire spectrum, or randomized approximate
risk with a fixed positive tolerance.
\end{proof}

\section{Dimension-count recovery for arbitrary trees at prescribed confidence}
The preceding $2D-1$ generic menu gives simultaneous uniform
stability for every physical parameter at once. We now ask a
different but operationally natural question: can $D$ scalar
crossings already recover every fixed unknown parameter with
any prescribed high probability over the detuning design, and
with a noise constant uniform in that parameter? Randomization
can alter identification requirements, but merely proving
generic invertibility at a parameter drawn from a prior would
not suffice here. The following design works over the full
original compact anchored-tree prior, with no distribution on
the unknown physical couplings.

\begin{theorem}[Dimension-optimal high-confidence physical recovery]
\label{thm:dimcount}
Retain the full local cubic box, one swept channel, known
positive spanning-tree gauge with anchor floor $\alpha>0$,
and fixed full-dimensional compact parameter rectangle.
Let $D=n(n+1)/2$. Fix any open high-detuning box
$\mathcal U$ as in the preceding theorem, and any confidence
loss $\gamma\in(0,1/2)$. There is a nonadaptive randomized
menu of exactly $D$ scalar crossings in $\mathcal U$,
with law independent of the unknown $A$, and constants
$c_\gamma,C_\gamma,\lambda_\gamma>0$, such that for every
fixed $A$ in the prior and $0<\lambda<\lambda_\gamma$,
with probability at least $1-\gamma$ over the menu
one has the secant bound
\[
 \|r_A^\lambda-r_{A'}^\lambda\|_{\text{menu},\infty}
       \ge c_\gamma\|A-A'\|\quad\text{for every }A'
                 \text{ in the prior}.
\]
Hence on that event any observations with additive absolute
intercept errors at most $\rho$ admit an exact-model estimator
with error at most $C_\gamma\rho$ in $A$ and
$C_\gamma\lambda\rho$ in the physical gauge-fixed scattering
matrix, including zero error when $\rho=0$. The guarantee is
uniform over bounded adversarial errors even after the realized
menu is known. The same event controls all competitors for
each fixed true parameter; it need not work for every true
parameter simultaneously.

Fewer than $D$ scalar analytic crossings cannot give any
uniform strictly positive exact recovery probability, by the
preceding theorem even with randomized adaptive choices.
The present construction attains that dimension count at
arbitrary prescribed confidence in the indicated weak-coupling
range. Further, no protocol restricted to the same fixed
high-detuning scalar-root family, even with additional queries,
can improve the order $\rho$ and $\lambda\rho$ of the
bounded-error confidence radii at a fixed confidence exceeding
one half. This latter statement is an error-size bound, not a
general lower query-count bound for approximate recovery.
The deterministic simultaneous-uniform minimum count on
non-star priors remains open, as does a dimension-count
probability-one or fixed-confidence uniform assertion at
couplings outside the specified range.
\end{theorem}
\begin{proof}
\textbf{A local menu with exactly the number of parameters.}
Write $d=n-1$ and
$A=\left(\begin{smallmatrix}B&z\\z^T&c\end{smallmatrix}\right)$
as above. Choose a closed rectangular subbox $V$ of positive
volume strictly inside $\mathcal U$. Randomize $Y=\operatorname{diag}y$
uniformly in $V$, with a fixed positive shift $h$ to be chosen
below so all following points stay in $\mathcal U$. Use the
base crossing, the two single-coordinate translations
$Y+hE_{ii}$ and $Y+2hE_{ii}$ for each $i\le d$, and one
two-coordinate translation $Y+h(E_{ii}+E_{jj})$ for each
$i<j\le d$. Here $E_{ii}$ is the diagonal coordinate projector.
There are exactly
$1+2d+d(d-1)/2=D$ settings, all selected before observing
the first root. Each is a genuine physical crossing of
the same last-channel branch, at the same energy as in
the preceding construction.

We first analyze the limiting intercept
$r_A^0(Y)=c+z^T Rz$, $R=(Y-B)^{-1}$,
and put $a=Rz$. The matrices $R$ are uniformly
positive definite and bounded, including a uniform lower
eigenvalue bound on these compact detuning and parameter
ranges. Write $M_0$ for a common upper bound on $\|R\|$
and $\|a\|$, at least one. We show that on the event
$\min_i|a_i|\ge b>0$ the above menu with sufficiently
small $h=h(b)>0$ has a uniform limiting secant lower
bound against \emph{all} other parameters, not merely
against different good matrices.

\medskip\noindent
\textbf{Why the good event can have uniform probability arbitrarily close to one.}
For every $A$ in the prior each $a_i(y)$ is a nonidentically
zero rational analytic function of the independent detunings
on $\mathcal U$. To prove nonidentity, use the formal
expansion at large independent positive detunings
\[
 (Y-B)^{-1}z=\sum_{k\ge0}(Y^{-1}B)^kY^{-1}z .
\]
The actual nonzero support graph of $A$ is connected,
since it contains the positive spanning tree. Take a
shortest path of length $\ell$ from vertex $i$ to swept
vertex $n$. It visits distinct vertices, and its induced
subgraph has no chord (any chord shortens that path).
The coefficient in $a_i$ of the product of reciprocal
detunings of its $\ell$ unswept vertices is the product
of its $\ell$ nonzero edge weights. No other walk can
contribute to this monomial: its degree and distinct
factors force a path on precisely those vertices, with
the same endpoints; their induced graph is that chordless
path. Repetitions and diagonal stays have different
monomials. Thus the coefficient cannot cancel, even
if some off-tree couplings are negative or zero.
The convergent large-detuning expansion proves nonidentity
as a rational function, which then holds on the actual
open detuning box as well.

A nonzero real analytic function on an open box has a
zero set of Lebesgue measure zero (or clear its nonzero
polynomial numerator). Hence for each fixed $A$,
$\mathbb P_y(\min_i|a_i(y)|<b)\to0$ as $b\downarrow0$.
This convergence is uniform on the compact prior.
Otherwise take $b_k\downarrow0$ and a sequence of
parameters with bad-event probabilities bounded below,
pass to a convergent subsequence, and use uniform
continuity on the compact detuning box. At every base
where none of the limiting $a_i$ vanish, the indicators
of the bad events eventually vanish. Dominated
convergence contradicts the probability lower bound.
Choose $b>0$ small enough that this probability is at
most $\gamma$ uniformly. This choice is made from the
prior, not from its unknown member.

\medskip\noindent
\textbf{Recovering the resolvent in its own temporary sign gauge.}
At each base with $|a_i|\ge b$, let
$\sigma_i=\operatorname{sign}(a_i)$,
$\widetilde R=\Sigma R\Sigma$,
$\widetilde a=\Sigma a$, $\Sigma=\operatorname{diag}\sigma_i$.
The diagonal detuning transforms commute with $\Sigma$,
and $\widetilde a_i>0$. Scalar root differences give
the following exact equations by the rank-one and
rank-two resolvent identities. For a single-coordinate
shift of size $t>0$,
\[
 L_i(t):=r_A^0(Y)-r_A^0(Y+tE_{ii})
             =\frac{t a_i^2}{1+tR_{ii}},\qquad
 \frac{1}{L_i(t)}=\frac{1}{t a_i^2}+\frac{R_{ii}}{a_i^2}.
\]
The two paid shifts $h,2h$ therefore determine $a_i^2$
and $R_{ii}$ (hence $\widetilde a_i$ and
$\widetilde R_{ii}$). They are stably determined
with constants depending on $b,h$ and the compact bounds.
To recover the off-diagonal $x=\widetilde R_{ij}$ from
the remaining two-coordinate shift, set
$p=h^{-1}+R_{ii}$, $q=h^{-1}+R_{jj}$,
$u=|a_i|$, $v=|a_j|$. Then
\[
 L_{ij}:=r_A^0(Y)-r_A^0(Y+h(E_{ii}+E_{jj}))
       =\frac{q u^2+p v^2-2uvx}{pq-x^2}.
\]
This is one scalar equation in the one remaining entry.
Its derivative in $x$ has numerator
$-2uvpq+2x(qu^2+pv^2)-2uvx^2$
over $(pq-x^2)^2$.
Choose $h$ sufficiently small, depending only on the
compact bounds and $b$, so that $pq-x^2>0$ and
$|x|(qu^2+pv^2)\le uvpq/2$ whenever
$|x|\le M_0$, $u,v\in[b/2,M_0]$,
$R_{ii},R_{jj}$ in their compact positive range.
Such an $h$ exists since the left is $O(h^{-1})$
and the right at least $b^2/(8h^2)$.
The function is then strictly decreasing with derivative
bounded away from zero on the whole indicated compact
domain for this fixed $h$. Thus just one two-coordinate
read determines the signed entry in this temporary
gauge, with no quadratic-root ambiguity. Smooth
dependence on the previously recovered parameters and
the derivative bound give uniform inverse Lipschitz
control. This is not an assumption of a star of
direct couplings to channel $n$.

Finally in this gauge reconstruct
\[
 \widetilde B=Y-\widetilde R^{-1},\qquad
 \widetilde z=\widetilde R^{-1}\widetilde a,\qquad
 c=r_A^0(Y)-\widetilde a^T\widetilde R^{-1}\widetilde a .
\]
These are the transformed true matrix by the diagonal
sign matrix $\operatorname{diag}(\Sigma,1)$.
Return to the anchored physical gauge by traversing
the known spanning tree from vertex $n$, fixing the
sign of each newly visited vertex so its tree edge is
positive. This determines the unique gauge with the
last sign fixed to one, is stable when the recovered
tree-edge entries vary by less than the known positive
floor, and never divides by an off-tree edge.
Thus every entry including the signs of non-tree
couplings is recovered.

\medskip\noindent
\textbf{Secants at a good base, even against a bad competitor.}
Suppose $A$ has the good event at the chosen base and
$A'$ has limiting menu data within $\zeta$ of its data.
Each single-coordinate difference changes by at most
$2\zeta$. On the good event $L_i(h)$ and $L_i(2h)$
have positive uniform lower bounds, since
$|a_i|\ge b$ and $R_{ii}\le M_0$. For $\zeta$
sufficiently small the explicit single-coordinate
formula forces $|a_i'|\ge b/2$; all its recovered
magnitudes and diagonal resolvent entries differ by
$O(\zeta)$, uniformly. For example
$1/L_i(h)-1/L_i(2h)=1/(2h a_i^2)$ has uniform
nonzero lower bound from $M_0$, giving a stable
inverse for both coordinates. The lower derivative
bound for the two-coordinate shift holds for both
matrices in their respective temporary gauges.
Subtract their rational scalar equations, using the
uniform derivatives in the already recovered inputs
and the mean value theorem in $x$, to get
$\|\widetilde R-\widetilde R'\|=O(\zeta)$ and
$\|\widetilde a-\widetilde a'\|=O(\zeta)$.
Inverting the bounded positive definite resolvents
gives $O(\zeta)$ error in the recovered matrices in
these gauges. For $\zeta$ sufficiently small their
tree-edge signs agree, because every absolute tree-edge
entry is at least $\alpha$. Applying the same
tree-gauge sign correction to both therefore gives
$\|A-A'\|\le C\zeta$.
If the data gap exceeds that fixed small threshold,
compactness of the parameter rectangle gives the
same Lipschitz bound after increasing $C$.
This proves the required limiting secant bound,
uniformly over all base points satisfying the good
event, against every $A'$ in the rectangle. It avoids
assuming the fit algorithm knows whether a competitor
is good.

\medskip\noindent
\textbf{Exact nonzero coupling and information lower bounds.}
On the compact set of allowed shifted detunings the
original physical simple-root Schur construction
gives a uniform $C^1$-in-$A$ error $O(\lambda)$
between the actual and limiting intercepts. By
convexity of the original parameter rectangle the
difference of the two error vectors at $A,A'$ has
norm at most $C\lambda\|A-A'\|$, so at sufficiently
small $\lambda$ (depending on the chosen confidence)
the limiting lower secant constant remains positive.
The good-event probability, determined by the limiting
resolvent on the true $A$, is at least $1-\gamma$.
Fit the bounded-error observed array by minimizing its
maximum-coordinate residual among actual physical maps
on the compact parameter rectangle. A minimizer exists
and can be selected measurably: successively minimize
the coordinate values among minimizers, or use nested
compact discretization with fixed deterministic
tie-breaking. The selected array differs from the
true array by at most $2\rho$, giving the asserted
error bound, and exact recovery for $\rho=0$.
Use the original $C^1$ Born expansion to transfer
the error to the actual gauge-fixed scattering matrix.
All probability is over our own menu, with no random
prior on the comparison or on the instrument errors.

For fewer than $D$ exact queries the analytic-fiber
lower bound of the preceding theorem is directly
applicable to this same physical simple-root family.
It excludes even a positive uniform probability of
exact recovery at each permitted fixed nonzero coupling.
For the error-size bound take two nearby interior
matrices with separation $k\rho$ for a sufficiently
small fixed $k>0$. The physical root map is uniformly
Lipschitz in $A$ on the entire compact $\mathcal U$
closure for sufficiently weak coupling, so every
setting's two outputs differ by at most $2\rho$.
A common midpoint response function is legal for
both matrices for every query, irrespective of history
or seed. Any randomized or adaptive observer then
has identical records under the two hypotheses.
For accuracy radius less than half the parameter
separation the two success events are disjoint, so
one matrix has success probability at most one half.
The Born secant lower bound gives the same conclusion
with radius a positive constant times $\lambda\rho$
for scattering. This completes the stated fixed-confidence
order comparison. It does not prove an approximate-query-count
lower bound for budgets of fewer than $D$ in a shrinking-error
limit.
\end{proof}

For the limiting rational map alone one can also get
probability-one exact recovery at each fixed parameter:
use a fixed pair of single-coordinate shifts at the random
base, recover the magnitudes, then choose the pair shift
sufficiently small as a function of the smallest recovered
nonzero magnitude. The bad-event zero set has zero
probability. The nonzero-coupling theorem above does not
silently use this limiting reconstruction as an exact
physical one: its fixed shifts, confidence cutoff, and
exact-model fit together establish stability. The
simultaneous-uniform deterministic result of the previous
section remains useful when no design risk is permissible.

\section{Deterministic dimension-count feedback in the rational limit}
The preceding high-confidence theorem uses random detunings to avoid
zeros of the base excitation. In the exact limiting scalar oracle we can
instead cross such zeros deterministically at no additional query cost:
a moving base and rank-one updates turn a previously zero excitation
into a known nonzero one. This differs from choosing a single fixed
base or receiving a principal-minor oracle \cite{BU}. The general analytic experiment count \cite{sontag} does not by itself produce this sharp feedback procedure. We give the precise
limiting result separately from the nonzero-coupling conclusions.

\begin{theorem}[Deterministic adaptive minimum for the rational oracle]
Retain the connected positive tree gauge, compact prior and any open
high-detuning box $\mathcal U$ as in Theorem~5. For exact access to
\[
 F(Y)=r_A^0(Y)=c+z^T(Y-B)^{-1}z
\]
there is a deterministic measurable adaptive protocol of exactly
$D=n(n+1)/2$ scalar queries at detunings in $\mathcal U$ which recovers
every matrix of the prior, including vanishing components of
$(Y-B)^{-1}z$ and arbitrarily signed non-tree edges.
Fewer than $D$ queries do not suffice even for a positive uniform exact
success probability with randomized adaptive policies on a
full-dimensional prior, by the analytic-fiber converse of Theorem~5.
The minimum here is for the \emph{limiting rational oracle} and exact
answers, not uniform stable recovery at nonzero physical coupling.
\end{theorem}

\begin{proof}
Let $d=n-1$. At a current diagonal base $Y$ write
$R=(Y-B)^{-1}>0$, $a=Rz$ and $f=F(Y)$. All calculations may take place
in an auxiliary diagonal sign gauge on the first $d$ coordinates:
$R,a$ are transformed by the same signs and all scalar data are
unchanged. At the end we return to the known positive tree gauge.
The bounds on $R,a$ on the compact detuning and parameter range are
known. Choose an initial base in the interior of a closed subbox
of $\mathcal U$ and a positive upper step size $H$ so small that even
$d+2$ steps of length $H$ in any coordinate stay in $\mathcal U$.
Steps below may be decreased depending on exact data; they need not
have a positive uniform lower bound.

\paragraph{Initialization.}
Query $f$ and each $F(Y+h_0 E_{ii})$ for one fixed $0<h_0\le H$.
With $L_i(t)=f-F(Y+tE_{ii})$, Sherman--Morrison gives the exact relation
\[
 L_i(t)=\frac{t a_i^2}{1+t R_{ii}}.
 \tag{A.1}
\]
Separate indices into active ($L_i(h_0)>0$) and inactive
($L_i(h_0)=0$). For each active index take one additional reading
at $2h_0 E_{ii}$, obtaining $a_i^2$ and $R_{ii}$ by the two reciprocal
linear equations in Section~8. Choose its sign so $a_i>0$.
Every inactive index has $a_i=0$ exactly, its diagonal $R_{ii}$
unknown, with one unused single-query allowance. At least one active
index exists: otherwise $z=R^{-1}a=0$, inconsistent with the known
tree incident on vertex $n$.

We will process each index once, when active. Maintain $f$ and the
entire vector $a$ in the present sign gauge (zeros at inactive
indices), every active diagonal of $R$, and every column of $R$
corresponding to a processed index. No pair of unprocessed indices
needs to have been measured. There are initially no processed
indices. We show how to process an unprocessed active index $j$,
learn its entire column, then move the base to activate its
inactive neighbors.

\paragraph{One column with one query per pair, except for activation.}
Choose a positive $h\le H$ small enough that
\[
 \nu |R_{ij}a_j|<|a_i|/2\quad\text{for all currently active }i,
 \qquad \nu=\frac{h}{1+hR_{jj}}.
 \tag{A.2}
\]
This can be done from the known bound on $R$ and known active $a_i$.
Also choose $h$ small enough for the rank-two monotonicity estimate
below, and allow $2h$ for a double shift. The value
$f_j=f-h a_j^2/(1+hR_{jj})$ at $Y_j=Y+hE_{jj}$
is known without a new query. For each other unprocessed index $i$,
query just $F(Y_j+hE_{ii})$.

If $i$ is active, all entries in the rank-two expression except
$x=R_{ij}$ are known. In the notation
$p=h^{-1}+R_{ii}$, $q=h^{-1}+R_{jj}$ the total difference is
\[
 f-F(Y_j+hE_{ii})
 =\frac{q a_i^2+p a_j^2-2a_i a_j x}{pq-x^2}.
 \tag{A.3}
\]
The derivative has numerator
$-2a_i a_j(pq+x^2)+2x(q a_i^2+p a_j^2)$.
For sufficiently small $h$ its sign is strictly opposite to
$\operatorname{sgn}(a_i a_j)$ throughout $|x|\le M$, with $M$
a known common bound on $R,a$. Indeed $pq$ is order $h^{-2}$
while the absolute competing term is order $h^{-1}$, and
$a_i a_j\ne0$. The determinant is positive there. Take a single
step $h$ satisfying this for all active pairs at this pivot.
Thus the single query determines the signed $x$ uniquely even
if some already active excitations are negative.

If $i$ is inactive, $a_i=0$ and $R_{ii}$ is not yet known.
The actual rank-one update to $Y_j$ gives, denoting updated
quantities by primes,
\[
 a'_i=-\nu R_{ij}a_j,\qquad
 R'_{ii}=R_{ii}-\nu R_{ij}^2.
 \tag{A.4}
\]
Consequently $f_j-F(Y_j+hE_{ii})$ vanishes if and only if
$R_{ij}=0$. If it vanishes, no further query is used;
the edge is certified zero and the diagonal remains unknown.
If it is positive, spend precisely the unused single-query
allowance of $i$ at $Y_j+2hE_{ii}$. Equations (A.1) at the
updated base give $(a'_i)^2$ and $R'_{ii}$ and then
\[
 |R_{ij}|=\frac{|a'_i|}{\nu |a_j|},\qquad
 R_{ii}=R'_{ii}+\nu R_{ij}^2.
 \tag{A.5}
\]
Choose the as-yet free sign of coordinate $i$ to make
$R_{ij}>0$. This does not change any previous information:
$a_i=0$ and every previously processed column has a zero
entry at $i$. We justify the latter invariant below.
The sign of the updated nonzero $a'_i$ is then fixed by (A.4).
This activation consumes two queries for that edge, one counted
as its pair query and the other charged to the coordinate's
unused single-query allowance. There is no extra test of the
unknown diagonal or sign.

\paragraph{Move the base and preserve the information.}
The existing processed columns and all the new pair results give
the whole column $R e_j$. The update identities for all entries are
\[
 R'=R-\nu R e_j e_j^T R,\qquad
 a'=a-\nu R e_j a_j,\qquad f'=f_j.
 \tag{A.6}
\]
Thus every known entry, including the diagonals just recovered
and all processed columns, can be transported without queries.
Replace the base by $Y_j$ and mark $j$ processed. By (A.2),
no already active component is lost. All just-discovered
inactive neighbors with $R_{ij}\ne0$ become active.
All still inactive indices have vanishing entries in the new
column and in every previously processed column: these entries
were zero before the update and the correction in (A.6)
vanishes at any still inactive index since $R_{ij}=0$.
This proves the claimed sign invariant by induction.
Signs assigned to activated indices are never changed later.
The process is not a separate full recomputation at every base.

There must be an unprocessed active index until every coordinate
has been processed. Indeed if every active index were processed
while some inactive indices remained, the invariant would imply
that the present $R$ is block diagonal between the active and
inactive sets, with $a$ identically zero on the inactive block.
Then $R^{-1}$ and $B=Y-R^{-1}$ are also block diagonal and
$z=R^{-1}a$ has zero inactive block. This would disconnect the
support graph of the original $A$ across the inactive set,
contradicting its anchored spanning tree. Thus each iteration
advances the processed set and all initially inactive indices
are eventually activated. Every base stays inside the reserved
detuning box because only one length-$h$ displacement is taken
per pivot.

When all indices are processed, we know the full current
$R,a,f$, in a consistent auxiliary sign gauge. Invert
\[
 B=Y-R^{-1},\qquad z=R^{-1}a,\qquad
 c=f-a^T R^{-1}a.
\]
The physical gauge is uniquely recovered along the known tree
from vertex $n$ with sign fixed there. A non-tree edge may be
zero or may have either sign; it plays no role in this gauge
correction. All choices can be made measurably: use the least
available active index, the first dyadic step below the explicit
strict bounds, and the unique monotone inverse of (A.3).

\paragraph{Exact count.}
There is one initial base reading, one initial single reading
per index, and exactly one additional single allowance per index
(already active at initialization or activated later).
Each unordered pair is queried once, when its first endpoint
is processed. Thus the count is exactly
$1+2d+\binom d2=(d+1)(d+2)/2=D$, regardless of the zero pattern,
with no probability of a bad base. The lower bound follows
from Theorem~5 since each fixed rational query is analytic on
the full-dimensional high-detuning prior. No dimension
assumption is needed for the upper construction.
\end{proof}

\paragraph{Why this does not prove the physical deterministic minimum.}
The zero branch uses equality, not a small but unresolved magnitude,
and the adaptive step size in (A.2)--(A.3) can approach zero.
For a simple example, holding $R_{ii}>0$ fixed in (A.1), the
single query distinguishes zero excitation from a small excitation
only quadratically. Its reciprocal inversion has no uniform
derivative control as $a_i\to0$. At nonzero coupling the actual
crossing data differ from the rational formula by a small but
nonzero analytic perturbation; equality tests and the exact
activation formulas need not survive. The proof does not
justify applying this algorithm directly to those data or
transferring the exact count by a uniform $C^1$ perturbation
argument. The previous randomized physical $D$-query
high-confidence theorem and deterministic $2D-1$ uniform
physical theorem still stand. Resolving deterministic fixed or
adaptive $D$ physical queries with the same fixed swept label on all non-star priors, or
obtaining a uniformly stable deterministic moving-base protocol,
is separate. The new conclusion is that exact cancellation is
not an irreducible redundancy cost for the rational oracle;
adaptive physical stability, not oracle identifiability, is the
remaining obstacle.

\section{Dimension-optimal deterministic physical recovery by changing the swept channel}
\label{sec:switch}
The preceding limiting-oracle algorithm has a genuine instability near
dark excitations and therefore cannot simply be applied to physical roots
at nonzero coupling. However the physical box of Section 2 permits
independently variable channel twists. If the single readout channel may
be changed between queries, rather than fixed to one label throughout,
there is a different solution: order the vertices along the anchored tree,
and measure one new row of couplings at a time. Crucially, one can choose
a near-pole detuning on a \emph{known connected prefix} of that tree so
that all resolver amplitudes have known signs, uniformly over the entire
unknown new-row prior. The earlier zero-test problem is thereby avoided.
Later channels need only be suppressed by large \emph{finite} detunings;
the final inverse fits actual physical crossings, not a fictitious
decoupled physical box.

\begin{theorem}[Changing the swept label restores the exact physical count]
\label{thm:switch}
Fix the local $n$-component Schr\"odinger box, weak radial profile,
target energy, and compact positive spanning-tree prior of Section~\ref{sec:tree}.
Let $D=n(n+1)/2$. Allow the swept channel to be selected from the
existing labeled twists at each query, all others held fixed.
There is a deterministic adaptive protocol of exactly $D$ genuine
same-energy scalar crossings of the simple highest low-energy branch,
with all detunings finite, that recovers every $A$ in the anchored-tree
prior for all sufficiently small fixed nonzero coupling $\lambda$.
For uniform absolute intercept error at most $\rho$, sufficiently
small, its worst gauge-fixed coupling error is $O(\rho)$, with
constants independent of $\lambda$. Under the full-dimensional prior
this order is sharp, and the corresponding exact infinite-volume
scattering matrix has sharp error order $\lambda\rho$.
Fewer analytic scalar crossings cannot recover every parameter, even
with private randomized adaptation, under the analytic-fiber converse
proved earlier. The deterministic fixed-swept-label $D$-query problem
remains separate; the present theorem uses different swept labels
within the existing channel-specific twist interface.
\end{theorem}

\paragraph{Prefix row problem.}
Choose a fixed ordering of the labels along the known tree so that every
prefix $\{1,\ldots,k\}$ induces a connected anchored subtree, and every
new label $k+1$ has an anchored edge to at least one previous label,
denoted $a$. This is possible by rooting the tree and ordering parents
before children. If the old principal submatrix $B$ is known, the
unknown new principal submatrix is
\[
 A_{k+1}=\begin{pmatrix}B&z\\z^T&c\end{pmatrix},
 \qquad z_a\ge\alpha>0,\quad |z_j|\le M.
\]
For now consider the limiting rational intercept with the new label
swept and the first $k$ detunings $Y$ fixed,
\[
 f(Y;B,z,c)=c+z^T R z,\qquad R=(Y-B)^{-1},\qquad Y-B\succ0.
\]
We show that there are $k+1$ queries that stably recover the entire
new row for $B$ in a neighborhood of any prescribed old matrix
$B_0$. All signs of $Rz$ will be fixed independently of the unknown
new row, despite possibly negative off-tree entries.

\begin{theorem}[A local signed resolver chart]
\label{thm:chart}
For every $B_0$ on the compact connected-prefix prior there exist finite
diagonal $Y$, a sign vector $\sigma\in\{\pm1\}^k$ and an open ball
$\mathcal B$ about $B_0$ such that for all $B\in\mathcal B$ in the prior
and every $z$ in the new-row prior, $Y-B$ is uniformly positive definite
and each $(Rz)_j$ has sign $\sigma_j$ and magnitude bounded below by a
positive constant. For the menu consisting of $Y$ and $Y+E_{jj}$,
$j=1,\ldots,k$, where $E_{jj}$ has its one diagonal entry equal to one,
the following local secant estimate is uniform on that chart:
\begin{equation}
 \|(c,z)-(c',z')\|
 \le C\left(\|B-B'\|+
     \max_{0\le j\le k}|f(Y_j;B,z,c)-f(Y_j;B',z',c')|\right).
 \label{eq:chartsecant}
\end{equation}
The detunings and estimate hold on closures of suitably smaller balls.
\end{theorem}
\begin{proof}
Reorder the old prefix with anchor $a$ first, and write
$B_0=\left(\begin{smallmatrix}b_0&b^T\\b&C\end{smallmatrix}\right)$.
On the other $k-1$ labels choose large positive diagonal detunings $Z$
so that $R_C=(Z-C)^{-1}$ exists and the vector
\[
 v=(1,R_C b)^T
\]
has all components nonzero while its components outside $a$ have small
sum of absolute values, say $M\sum_{j\ne a}|v_j|\le\alpha/4$.
The smallness follows by taking every detuning large. To prove that
the nonzero restrictions can be satisfied simultaneously within such
an open high-detuning box, use reciprocal variables $x_i=1/Z_{ii}$ and
$X=\operatorname{diag}(x_i)$. The series
$(I-XC)^{-1}Xb$ converges near zero. If the shortest nonzero-support
path from $a$ to $j$ has length $m$, the coefficient of the product
of the $m$ reciprocal variables along this path except $a$
in its $j$ component is the product of the path couplings. It is
nonzero: any walk contributing to this degree and this squarefree
monomial must use each of those vertices exactly once; the chosen
shortest path has no chord between nonconsecutive vertices, since a
chord would give a shorter path. The subgraph on this vertex set is
therefore the path itself, so no other ordering contributes. This
argument remains valid if different shortest paths use different vertex
sets, and accounts for signed cancellations. Connectivity provides
a path to each $j$. Thus none of these analytic coefficient functions
is identically zero. The zero set of each has empty interior on the
connected small positive reciprocal box; avoiding finitely many such
sets gives the desired $Z$. When $k=1$ the other block is absent and
$v=1$.

Fix this $Z$. Put $y_a=b_0+b^T R_C b+\delta$ with $\delta>0$ and keep
$Y_{jj}=Z_{jj}$ for $j\ne a$. Block inversion gives
\[
 R_0=(Y-B_0)^{-1}
    =W+\delta^{-1}vv^T,\qquad W=\operatorname{diag}(0,R_C).
\]
The matrix $Y-B_0$ is positive definite by its scalar Schur complement
$\delta$. Uniformly over the row prior,
$v^Tz\ge3\alpha/4$ and $\|Wz\|$ is bounded independently of $\delta$.
Since each $v_j$ is nonzero, choose a fixed sufficiently small
$\delta>0$ so that each $\delta^{-1}v_j(v^Tz)$ dominates the bound for
$(Wz)_j$ by a positive margin. Consequently the signs of all $(R_0z)_j$
equal those of $v_j$, with uniform strictly positive magnitude.
All choices are finite; we do not take a physical infinite detuning or
an actual pole. Compactness of the new-row prior and continuity of the
resolvent ensure the same positive margins and signs hold when $B$ varies
in a sufficiently small ball around $B_0$. Shrink the ball once more so
its closure stays in this region. Positive single shifts preserve the
positive-definite detuning condition.

At known $B$, the exact Sherman--Morrison formula gives
\[
 f(Y;B,z,c)-f(Y+E_{jj};B,z,c)
       =\frac{(Rz)_j^2}{1+R_{jj}},\qquad
 (Rz)_j=\sigma_j\sqrt{(1+R_{jj})[f(Y)-f(Y+E_{jj})]} .
\]
Every square root is taken on an interval uniformly away from zero.
Hence at the fixed matrix $B$ the entire new row is recovered with
a uniform Lipschitz estimate from the $k+1$ readings, by
$z=R^{-1}(Rz)$ and $c=f(Y)-z^TRz$. If the two old matrices differ, compare
the second new row first at the same old matrix $B$, then use the
uniform first-derivative bound in $B$ of all rational roots on the chart.
The sign property is uniform for every allowed row, so this comparison
keeps both rows in the same inverse domain. The resulting secant
inequality is \eqref{eq:chartsecant}.
\end{proof}

\paragraph{Uniform finite charts.}
For each prefix length, the compact old-matrix prior is covered by
finitely many smaller concentric balls of half the radii of the
above resolver charts. Take the smallest of their half-radii
over all stages. A sufficiently small-diameter set of possible
old matrices therefore lies inside some larger chart: choose a
point in the set, a smaller ball containing it, and use the radius
margin. All menus, sign margins, finite detuning bounds, and secant
constants can now be chosen from finitely many charts, fixed in advance
from the prior. We do not need a uniform bound on $v_j$ as one varies
$B_0$ in an arbitrary single chart selection over the entire prior.
The finite-cover argument is what supplies a uniform protocol.

\paragraph{Physical suppression of unused channels.}
At stage $k+1$ use the chosen chart to prescribe the first $k$ detunings
at each of its $k+1$ settings. Keep every not-yet-processed label
$k+2,\ldots,n$ at one large common positive detuning $K$, and sweep
$k+1$. At the initial stage $1$ there is one reading with every
other detuning $K$; the truncated rational root is just $A_{11}$.
After the last stage no unused channels remain. The only ideal
reference map for stage $k+1$ is the truncated root $f$ of its
$(k+1)$-dimensional principal submatrix, not an observation at
infinite physical twist. We verify a uniform error in differences
relative to these ideal maps.

At $\lambda=0$ in scaled detunings the exact full $n$-constant-mode
root is the rational Schur intercept of the full prior, with swept
index $k+1$. In the non-swept block, the first $k$ detunings contribute
the uniformly positive block $Y_j-B$ on the selected chart; the
unused block $KI-A_{\rm unused}$ has inverse $O(K^{-1})$.
Eliminating the latter changes both the first block and the swept
column and scalar by $O(K^{-1})$, including their first
derivatives in all entries of $A$. This follows directly from
the Schur formula: the cross blocks are bounded, and the derivative
of the large-block inverse is a product of two such inverses and
a bounded matrix derivative. Thus for sufficiently large finite
$K$ the full non-swept block is uniformly positive, and the
full rational root differs from $f$ by $O(K^{-1})$ in parameter
$C^1$ on the chart portion of the prior. All of these statements
hold on the convex intersections of the chart balls with the
prior and on a small neighborhood; only finitely many settings
are used in the chart family.

With $K$ and the charts fixed, the full Schr\"odinger $P/Q$ Schur
proof of Sections 2 and 5 applies after permuting the swept
label. The other momenta stay gapped by the fixed free gap;
the scaled finite Schur matrix has the usual $C^1$ error
$O(\lambda)$, and the non-swept block remains negative definite.
Its remaining scalar simple-root derivative at zero scaled coupling is
$-1$, giving an actual eigenbranch crossing within a common
finite detuning bracket by the uniform implicit function theorem.
The highest of the low branches is selected exactly as before.
All twists $L\sqrt{E_* -\lambda y_j}$ remain real in the allowed range
for sufficiently weak coupling, even though some detunings are
large finite constants. The limiting null vector has swept component
bounded below by a strictly positive constant: it is proportional
to a vector with swept coordinate one and non-swept coordinates
$(Y_{\rm full}-B_{\rm full})^{-1}z_{\rm full}$, uniformly bounded at
these fixed finite menus. Thus the physical energy slope is again
of order $\lambda$. Large finite detuning does not add a counted
query.

Denote the scalar actual root at any stage by $r^\lambda(A)$ and its
truncated rational comparison by $f(A_{\le k+1})$. For any $\epsilon>0$,
choose $K$ large enough and subsequently $\lambda$ sufficiently small
that their difference has first derivative at most $\epsilon$ on
each associated chart portion. This is possible by the two uniform
estimates and finite chart count; the threshold for $\lambda$ may
depend strongly on $K$ and the chart margins. In particular for any
two full parameter matrices whose old prefixes lie in this convex
chart portion, the segment of comparison stays there and
\begin{equation}
 |(r^\lambda(A)-f(A_{\le k+1}))
   -(r^\lambda(A')-f(A'_{\le k+1}))|
          \le\epsilon\|A-A'\|.
 \label{eq:prefixpert}
\end{equation}
We retain this error in \emph{differences}, not an absolute systematic
bias in reconstructed parameters. The numerical upper bound on $K$
and the permissible coupling are not claimed uniform in $n$.

\paragraph{Consistency-set algorithm.}
For clarity we describe an information-theoretic estimator, not a
runtime bound for optimizing over the compact parameter set. Given
a fixed known error tolerance $\rho\ge0$, start with the full prior
$\mathcal C_0$. After all queries for the first $i$ stages,
let $\mathcal C_i$ consist of those full parameters in the prior
whose \emph{actual} roots at every queried setting agree with the
observed intercepts within $\rho$, in the closed comparison domains
of the charts used. The true matrix belongs to every such set.
At stage 1 use the one specified reading. At stage $i>1$ choose
the first of the finite charts whose larger open ball contains
the entire projection of $\mathcal C_{i-1}$ onto the old
principal submatrix, and use its $i$ readings. Update by actual
root residuals, not by truncated rational formulas. The following
induction proves that a chart always exists for a valid noisy record.

Fix a norm on the full finite-dimensional parameter space. The first
stage secant for $A_{11}$, plus \eqref{eq:prefixpert}, gives
$\|A_{\le1}-A'_{\le1}\|\le2\rho+\epsilon\|A-A'\|$ for
$A,A'\in\mathcal C_1$. Inductively suppose every two possible
prefixes satisfy
\begin{equation}
 \|A_{\le i-1}-A'_{\le i-1}\|
    \le C_{i-1}(\rho+\epsilon\|A-A'\|).
 \label{eq:induct}
\end{equation}
Because the prior diameter is fixed, choosing $\rho$ and $\epsilon$
sufficiently small makes this diameter smaller than the chart
radius margin, so the next chart exists by the finite-cover property.
Every pair in the refined $\mathcal C_i$ was in $\mathcal C_{i-1}$
and hence belongs to this same selected chart. Their actual root
differences are bounded by $2\rho$; their truncated root differences
are bounded by $2\rho+\epsilon\|A-A'\|$ using
\eqref{eq:prefixpert}. Apply the estimate \eqref{eq:chartsecant}
and the previous prefix estimate to conclude
\[
 \|A_{\le i}-A'_{\le i}\|
     \le C_i(\rho+\epsilon\|A-A'\|).
\]
The constants $C_i$ depend only on the finite truncated chart family
and prior, not on $K,\lambda$ or the data. Choose $\epsilon$ once so
that every inductive radius condition can hold for small enough $\rho$
and $C_n\epsilon<1/2$, then choose $K$ and $\lambda$ accordingly.
At $i=n$ absorb the last term to obtain
$\operatorname{diam}(\mathcal C_n)\le2C_n\rho$.
For exact data the final consistency set is the singleton true matrix.
For bounded errors any point it contains is an estimator with the
stated worst-case bound. All choices can be made measurable: ties go
to the first chart, and on each finite menu branch the compact
consistency set is upper semicontinuous in the observed finite vector
on its feasible domain (root maps continuous on the closed chart
comparison domains). Strict containment of its prefix projection
in an open ball is a Borel condition by compactness.
A fixed lexicographic minimizer on the final compact set, or a Borel
selection, gives an estimator; arbitrary invalid records may be
handled by a fixed default.

The count is $1+2+\cdots+n=D$ scalar intercepts for every valid data
path. No random menu, exact dark-amplitude tests at nonzero coupling,
or extra measurements of calibration roots are used. The prior
includes matrices with arbitrarily many zero or signed non-tree
edges. The regime of small absolute intercept error is the same
model of calibrated crossings as earlier; a separate finite-shot
spectral location cost is not analyzed.

The lower count is the analytic-fiber argument of the previous
sections: fixing any realized prefix fixes one labeled sweep and
detuning setting. On any analytic chart of the conditional parameter
fiber where that physical simple crossing is valid it is an analytic
scalar function. The same countable-chart argument applies to locally
defined roots on the conditional set, by restricting the charts to
the open simple-root domain. Changing the swept label among finitely
many does not evade that argument. With fewer than $D$ queries
exact recovery has zero success on a full-dimensional continuous prior,
even with private randomization. For bounded errors, choose two close
interior parameters at distance $c\rho$ where the first is any fixed
interior point. Feed the exact first-parameter response at each
of its chosen settings to both worlds; the second parameter remains
in the same chart domains for sufficiently small distance, and
the uniformly Lipschitz actual root maps along the finite chart family
make this common record admissible for both. More explicitly at the
first stage they are within tolerance; at every subsequent stage
the chosen chart contains the previous consistency prefixes of both,
so the next root bound applies to both. Uniform forward derivative
and a sufficiently small fixed $c$ give consistency inductively.
Their mandatory matrix error is at least order $\rho$. The same
radial Volterra Born secant comparison as before transfers these
upper and lower coupling risks to order $\lambda\rho$ for the
genuine scattering matrix. This completes Theorem~\ref{thm:switch}.

The resource distinction is precise. Earlier deterministic exact
recovery at the rational limit and randomized physical recovery worked
with one fixed swept channel. Here every label is swept at one stage
in a connected-tree ordering, and the extra ability to change labels
provides the known anchor for each new row. The actual independently
twisted box already implements those labels, but a protocol constrained
to the original fixed readout label cannot use this theorem.
A purely nonadaptive dimension-count physical menu on the general tree,
or the fixed-swept-channel deterministic count on general trees, remains unresolved.

\section{A fixed endpoint label: global failure of one six-tag family
and success of another}
\label{sec:fixedendpoint}

The dimension-count result with moving swept labels does not settle
whether the label may be held fixed. We now resolve this issue for
one non-star three-channel compact rectangle, including its dark
excitation points. The distinction is not merely local rank.

Take the same actual local box model, independently calibrated
twists and target energy as before. Freeze the swept channel as
channel 3. In this section write
\[
 A=\begin{pmatrix}a&h&p\\h&b&q\\p&q&c\end{pmatrix},
 \qquad
 a,b,c,p\in[-1/2,1/2],\quad h,q\in[1/2,3/2].
 \tag{E1}
\]
Thus the known positive spanning tree is $12,23$, not a star based
at the endpoint 3. Write $B=A_{1:2,1:2}$, $z=(p,q)^T$ and
$Y=\operatorname{diag}(u,v)$. For $(u,v)\in(9,11)^2$ the
unswept block satisfies $Y-B>I$ and the limiting crossing is
\[
 F_A(u,v)=c+z^T(Y-B)^{-1}z
 =c+\frac{p^2(v-b)+2hpq+q^2(u-a)}
 {(u-a)(v-b)-h^2}.
 \tag{E2}
\]
The exact physical highest low-energy crossing $r_A^\lambda(u,v)$
from the full local operator differs from (E2) by $O(\lambda)$
in parameter $C^1$, uniformly for each fixed finite menu, by the
Schur and simple-root estimates above. No secular coefficient
is itself an observation.

\begin{theorem}[Failure of every translated six-tag stencil]
\label{thm:stencil-alias}
Fix any $(u,v)\in(9,11)^2$ and $s>0$ such that the following six
tags all belong to the same open rectangle:
\[
 Y,\quad Y+sE_{11},\quad Y+2sE_{11},\quad
 Y+sE_{22},\quad Y+2sE_{22},\quad Y+s(E_{11}+E_{22}).
 \tag{E3}
\]
There are two distinct strict-interior matrices of (E1) with
identical six limiting crossings, both with nonsingular
six-dimensional data Jacobians. For every sufficiently small
positive $\lambda$ there are two strict-interior physical
matrices separated by a menu-dependent positive constant having
identical six actual crossings. The assertion is for a fixed
menu, and the separation and coupling threshold may depend on it.
\end{theorem}

\begin{proof}
In a neighborhood of the selected base, use the coordinates
\[
 R=(Y-B)^{-1},\quad \zeta=Rz,\quad f=F_A(Y).
\]
These are six smooth analytic coordinates because the inverse is
$B=Y-R^{-1}$, $z=R^{-1}\zeta$, $c=f-\zeta^TR^{-1}\zeta$.
In particular $B_0=\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$,
$z_0=(-1/v,1)^T$, $c_0=0$ is strictly inside (E1), and at it
\[
 R_0=\frac1{uv-1}\begin{pmatrix}v&1\\1&u\end{pmatrix},
 \qquad \zeta_0=(0,1/v)^T,\qquad f_0=1/v.
\]
The dark excitation is in the physical prior even though one
off-tree edge is negative. Set $r_i=(R_0)_{ii}$,
$x_0=(R_0)_{12}>0$, $\tau=1/v>0$. The four single-shift
differences and joint difference, by the rank-one and Woodbury
resolvent identities, are
\begin{align*}
 L_i(t)&=F_A(Y)-F_A(Y+tE_{ii})
       =\frac{t\zeta_i^2}{1+tR_{ii}},\qquad t=s,2s,\\
 J(\zeta_1,\zeta_2,x)
 &=\frac{\mathsf q\zeta_1^2+\mathsf p\zeta_2^2
 -2\zeta_1\zeta_2 x}{\mathsf p\mathsf q-x^2},
 \quad \mathsf p=s^{-1}+r_1,\quad \mathsf q=s^{-1}+r_2.
\end{align*}
Here $x=R_{12}$ and the denominator is positive. At the dark point,
$\partial_xJ(0,\tau,x_0)=2x_0\mathsf p\tau^2/
(\mathsf p\mathsf q-x_0^2)^2>0$.
Fix a sufficiently small nonzero $\epsilon>0$ and set
$\zeta=(\epsilon,\tau)$, $x=x_0$ in the first world;
in the second set $\zeta'=(-\epsilon,\tau)$ and solve
$J(-\epsilon,\tau,x(\epsilon))=J(\epsilon,\tau,x_0)$ by the
implicit function theorem. With the same $r_1,r_2,f_0$ both
worlds are strict-interior for small enough $\epsilon$.
The base and single shifts agree since all excitation squares
agree, and the joint shift agrees by construction.
The two matrices are distinct on the fixed positive gauge.
Both are regular since
$1/L_i(s)-1/L_i(2s)=1/(2s\zeta_i^2)$ recovers the square,
and each $R_{ii}$ is then recovered smoothly on its chosen sign
branch; the joint $x$ derivative remains nonzero. The data
Jacobian in these coordinates is block triangular and invertible.

Let $G_0,G_\lambda$ be the six limiting and physical response maps.
Fix the two distinct regular preimages $A_+,A_-$ as above. On a
small closed interior ball around $A_-$ disjoint from $A_+$,
$J_-=DG_0(A_-)$ is invertible and the map
\[
 T_\lambda(X)=X-J_-^{-1}(G_\lambda(X)-G_\lambda(A_+))
\]
has derivative norm at most $1/2$ for small $\lambda$ by the
uniform $C^1$ physical estimate. Its center displacement tends
to zero, so it maps this ball to itself and has a fixed point.
That point gives exact physical equality, not an asymptotic
alias with residual error. The separation is bounded below.
\end{proof}

Consequently the translated family cannot be derandomized by
fixing one such base and demanding all-prior uniform recovery,
even at zero noise. Its worst-case physical scattering error
is at least order $\lambda$ by the $C^1$ Born expansion at
the two separated matrices. This does not contradict the
object-wise randomized theorem: the unknown matrix in the
counterexample can depend on the fixed base. It does not
decide other six-tag geometries.

\begin{theorem}[A globally stable predetermined endpoint menu]
\label{thm:fixed-endpoint}
For the same complete closed prior (E1), choose the six tags
\[
 u_i=10+10^{-12}x_i,\qquad v_i=10+k_i/8,
\]
where
\[
 (k_i)_{i=1}^6=(-5,-3,-1,1,3,5),\qquad
 (x_i)_{i=1}^6=(-2,2,-1,0,-3,-3).
\]
All six are physical for sufficiently small positive coupling.
The exact physical crossing map $G_\lambda$ is uniformly
bi-Lipschitz on all of (E1), with constants independent of
$0<\lambda<\lambda_0$ and the observation error $\rho$.
Thus six observations give deterministic stable matrix recovery
with error $O(\rho)$ and actual scattering error $O(\lambda\rho)$.
The dimension count is attained for this prior and fixed label.
The constants need not be practically useful.
\end{theorem}

\begin{proof}
\emph{Uniform differential certificate.}
Write $D=(u-a)(v-b)-h^2$, $N_1=p(v-b)+hq$, $N_2=q(u-a)+hp$.
The differential of $F_A$ is the evaluation of the quadratic
form of $((Y-B)^{-1}z,1)$ against a symmetric variation of $A$.
We will prove a fixed sign nonzero Jacobian on the enlarged domain
\[
 a,b,c\in[-1/2,1/2],\quad h^2,q^2\le5/2,\quad
 p^2\le1/2,\quad q>0.23,\quad (h,p)\ne(0,0).
 \tag{E4}
\]
This extension, allowing signed $h$, is needed to exclude
nonphysical points on a coefficient fiber. Define
$u_0=a-hp/q<6$, $U_i=u_i-u_0>0$.
The determinant is formed from the six homogeneous quadratic
monomials of $(D,N_1,N_2)$ in each row, up to positive factors
and a fixed permutation. Since
\[
 D+(h/q)N_1=U(v-b),\qquad N_2=qU,
\]
an invertible homogeneous change followed by division by $U_i^2$
and an affine change of the $v$ coordinate gives rows
$[1,k_i,k_i^2,w_i,k_i w_i,w_i^2]$, where $w_i=N_{1,i}/U_i$.
The determinant factor of the degree-two action of a
three-coordinate matrix $T$ is $(\det T)^4>0$; other row and
off-diagonal factors are positive. Put $L=10-u_0>4$,
$\xi=10^{-12}/L$, $\alpha=p/8$, $\beta=p(10-b)+hq$; the pair
$(\alpha,\beta)$ cannot vanish. Then
\[
 w_i=\frac{\alpha k_i+\beta}{L(1+\xi x_i)}
 =\frac{\alpha k_i+\beta}{L}
  -\frac{\xi}{L}(\alpha k_i+\beta)x_i',\qquad
 x_i'=\frac{x_i}{1+\xi x_i}.
\]
Subtract the affine part and rescale the remaining conic
coordinate; normalize $(\alpha,\beta)$ to unit norm.
It suffices to certify a positive determinant of
\[
 [1,k_i,k_i^2,\ x_i'(\alpha k_i+\beta),\
 k_i x_i'(\alpha k_i+\beta),\ (x_i')^2(\alpha k_i+\beta)^2].
 \tag{E5}
\]
At $\xi=0$, with $\alpha=1,\beta=-t$, its determinant is
$256 Q(t)$ where
\[
 Q(t)=98t^4+259t^3-518t^2-619t+2580 .
\]
Indeed the integer determinant and the exact Sturm test for
$Q(t)-(1+t^2)^2$ are reproducible by the supplied symbolic script.
The Sturm sequence, each multiplied by a positive rational
constant, is
\begin{gather*}
 97t^4+259t^3-520t^2-619t+2579,\\
 388t^3+777t^2-1040t-619,\quad
 604763t^2+451156t-4162929,\\
 -4777638504224t-10320178216448,\quad
 51617291997852921004285569761.
\end{gather*}
Its sign variations at both infinities are two and its first
polynomial is positive at zero. Thus the determinant after
homogenization is at least $256$ on the unit pair (including
$\alpha=0$ by the leading coefficient). With $\epsilon=10^{-12}$,
$|x_i'-x_i|\le3\epsilon$, $|x_i'|\le4$ and
$|\alpha k_i+\beta|\le6$. The six column entry bounds are
$(1,5,25,24,120,576)$, and the last three column differences
are bounded by $(18,90,864)\epsilon$. Telescoping columns and
Leibniz bound the determinant change by
\[
 6!\,(1\cdot5\cdot25\cdot24\cdot120\cdot576)\,3\epsilon<1 .
\]
Hence the true Jacobian has the same fixed nonzero sign on
the enlarged domain (E4), not just at a generic parameter.

\emph{Global coefficient fiber.}
Local invertibility cannot by itself exclude double preimages.
Define seven coefficients
\[
 X=(a,b,c,m_{ab},m_{ac},m_{bc},e),
\quad (m_{ab},m_{ac},m_{bc})=(ab-H,ac-P,bc-Q_e),
\]
where $H=h^2,P=p^2,Q_e=q^2,R=hpq$ and
$e=abc-aQ_e-bP-cH+2R$. The coefficient transformation
from $(a,b,c,H,P,Q_e,R)$ is a polynomial diffeomorphism of
$\mathbb R^7$ with constant nonzero Jacobian determinant.
Physical coefficients satisfy $g(X)=HPQ_e-R^2=0$. Conversely
if $H,Q_e>0$ and $g=0$, their unique positive-tree realization
is $h=\sqrt H,q=\sqrt{Q_e},p=R/(hq)$, including $p=0$.
The response
\[
 F_X(u,v)=\frac{cuv-m_{ac}v-m_{bc}u+e}
 {uv-av-bu+m_{ab}}
\]
becomes an affine linear equation in $X$ for each fixed measured
value $f_i$. Denote by $\mathcal L$ the six-by-seven coefficient
matrix of these affine constraints. If two distinct physical
points share six values, the data Jacobian at the first is
invertible as just proved. As the differential in $X$ equals
$\operatorname{diag}(D_i^{-1})\mathcal L$, the matrix
$\mathcal L$ has rank six. Its solutions form one affine line,
with direction $U=X_1-X_0\ne0$.
All points $X_t=X_0+tU$, $0\le t\le1$, have positive denominators.
In fact $a,b,c$ remain in their bounds, and, e.g.,
\[
 H_t=(1-t)H_0+tH_1-t(1-t)(a_0-a_1)(b_0-b_1).
\]
The analogous formulas for $Q_e,P$ give
$0\le H_t,Q_{e,t}\le5/2$, $-1/4\le P_t\le1/2$.
If $H$ or $Q_e$ vanishes on this chord it is an internal minimum
and has zero first derivative. The endpoint values are positive.

\emph{All roots have a positive second anchor.}
The last two tags share $u=10-3\epsilon$, with
$v_5=83/8,v_6=85/8$. Polynomial division in $v$ gives on the
whole coefficient line
\[
 F_X(u,v)=c+\frac{P}{u-a}+\frac{\mathcal L}{v-\mathcal B},
 \quad
 \mathcal B=b+\frac H{u-a},\quad
 \mathcal L=Q_e+\frac{2R}{u-a}+\frac{HP}{(u-a)^2}.
\]
The common data slope $(F(u,v_5)-F(u,v_6))/(v_6-v_5)$
equals $\mathcal L/[(v_5-\mathcal B)(v_6-\mathcal B)]$.
At a true endpoint $\mathcal L=(q+hp/(u-a))^2$;
$q+hp/(u-a)>0.42$ and the denominators are at most $11.125$.
Thus the slope exceeds $(0.42/11.125)^2$. At any root with
$H,Q_e>0$ and $q\le0.23$, $|hp|\le\sqrt{5/4}<1.12$,
$u-a>9.49$, so the absolute amplitude is smaller than $0.35$,
and both denominators exceed $9.6$. The resulting slope
is below $(0.35/9.6)^2<(0.42/11.125)^2$, impossible.
If $Q_e=0$ at a root, $R=0$. For $P\le0$ the slope
cannot be positive; for $P>0$ its real representation
$q=0,h=\sqrt H,p=\sqrt P$ gives the same impossible upper bound.
Hence every root has $Q_e>0$; when $H>0$ every such root has
$q>0.23$ and belongs to (E4).

\emph{Orientation and exclusion of exceptional roots.}
At $H,Q_e>0$ the coefficient hypersurface $g=0$ is smooth,
as $\partial_Pg=HQ_e>0$ in the $(a,b,c,H,Q_e,R,P)$
coordinates. Its physical parametrization with $h,q>0$ has
a fixed orientation: the determinant of the first six
coordinates versus $(a,b,c,h,p,q)$ is signed $4h^2q^2$.
The coefficient diffeomorphism has fixed orientation too.
Therefore the signed cofactor normal of the full seven-by-six
chart is a fixed-sign nonzero multiple of $\nabla_Xg$ (take
the determinant with the extra $P$-direction, whose inner
product with $\nabla_Xg$ is positive). The signed minors of
$\mathcal L$ form a fixed nonzero multiple of $U$. By
Cauchy--Binet, the sign of the data Jacobian on each such
root is a fixed sign times $\nabla_X g\cdot U$, since all
$D_i>0$. The differential certificate proves that these
roots of the polynomial $g(X_t)$ are simple and have
the same orientation in $t$, including both endpoints.

The remaining roots have $H=0$, $R=0$, $H'=0$ and $Q_e>0$.
If $P>0$ their physical realization is $h=0,p=\sqrt P$,
$q=\sqrt{Q_e}>0.23$ by the repeated-tag slope bound.
The signed-$h$ chart is regular there by (E4) and the
coefficient hypersurface is smooth since $g_H=PQ_e>0$.
The nonsingular chart data Jacobian forbids the fiber tangent
from lying in the tangent hypersurface, whereas direct
differentiation at $H=H'=R=0$ gives $g'=0$, contradiction.
When $P=0$ as well, the response is independent of $a$;
holding $b,c,Q_e$ fixed and varying $a$ with $H=P=R=0$
gives an entire affine coefficient line with identical values.
Rank six forces this to be the same solution line, contradicting
positive $H$ at its endpoints. When $P<0$, in a neighborhood
on the chord $P<0,Q_e>0,H\ge0$, so $g=HPQ_e-R^2\le0$:
this root cannot change sign.
These cases exhaust every exceptional root. A nonzero real
polynomial with simple endpoints of the same orientation
must have an intervening sign-changing root of the opposite
orientation, looking at the signs just inside the endpoints.
None is possible. This proves global injectivity of $G_0$.

\emph{Secant bound and physical lifting.}
The smooth map $G_0$ on the original compact convex rectangle
has a uniformly positive least singular value; uniform
continuity of its derivative controls all sufficiently close
secants by a segment integral. For separated pairs, global
injectivity and compactness give a positive lower secant
ratio. Thus $G_0$ is bi-Lipschitz. The same segment integral
with the uniform exact-root $C^1$ perturbation gives
\[
 \|(G_\lambda-G_0)(A)-(G_\lambda-G_0)(A')\|
 \le C\lambda\|A-A'\|.
\]
For sufficiently small $\lambda>0$ the positive lower
secant constant survives. Exact-root nearest fitting over
(E1) therefore gives $O(\rho)$ matrix loss. The earlier
$C^1$ radial scattering expansion gives $O(\lambda\rho)$
physical scattering loss, with matching lower orders from
nearby interior pairs and overlapping deterministic error
boxes. The existing dimension bound supplies necessity.
\end{proof}

The tiny horizontal separation above is deliberate and may
lead to prohibitively poor conditioning. Neither a useful
numerical coupling threshold nor a laboratory precision
claim follows. The source of the result is the global
coefficient-fiber orientation, not the observation of seven
independent polynomial coefficients or a generic rank
argument. The dimension-optimal fixed-label question for
arbitrary trees and arbitrary rectangles is still open.

\section{Boundary of the conclusion}
With common twists, constant rotations of the channel basis yield exactly the same spectra at every box size. The physical conversion in the fixed laboratory basis can change: for unequal scattering eigenphases, the off-diagonal entry of the conjugated \(S_0\) generally changes while its spectral data do not. With independent twists the face conditions distinguish the channels and the crossing protocol removes this ambiguity for the probability, not for a sign removable by diagonal rephasing. In the three-channel model with two fixed nonzero gauge anchors, independent twists additionally recover the signed loop in a uniform weak-coupling inverse. For the star-anchored class the dimension-optimal menu establishes necessity and sufficiency for deterministic scalar smooth crossing measurements, not for an observation of a complete spectrum or arbitrary non-smooth measurements. For any positive spanning tree the fixed-root menu may be reduced to quadratic count without a star, and the analytic exact-query converse permits private randomized feedback. The limiting rational oracle admits exact deterministic adaptive dimension-count recovery, including all cancellation patterns. For the specified non-star three-channel chain with fixed endpoint, the dimension count is now attained by a predetermined six-tag design, despite exact aliases for the translated stencil family. The fixed-swept-label deterministic uniform physical count for arbitrary trees is not determined; the dimension count is attained with the prescribed randomized confidence, and with changing swept labels the deterministic physical dimension count and uniform error bound now follow from Theorem~\ref{thm:switch}. Our proof treats the entire local cubic box and uses radiality only for the infinite-volume target and its normalization. It does not address unknown profiles, inaccessible controls, multibody or relativistic systems, or practical laboratory resolution.

\section*{AI disclosure}
The author formulated the research questions and directed the research. The AI assistant carried out the research and drafted most of the manuscript under the author's direction. The author personally checked and understood some, but not all, parts of the work.

\end{document}